\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Undecidability of the Alternating Parity Index on Full Binary Trees},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\setlist{leftmargin=*,itemsep=3pt,topsep=5pt,parsep=0pt}
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newcommand{\Dir}{\{0,1\}}
\newcommand{\Tree}{\mathcal{T}}
\newcommand{\Val}{\operatorname{Val}}
\newcommand{\Win}{\operatorname{Win}}
\newcommand{\good}{\mathsf{true}}
\newcommand{\bad}{\mathsf{false}}
\newcommand{\Ev}{\mathsf{E}}
\newcommand{\Ad}{\mathsf{A}}
\newcommand{\free}{\mathsf{f}}
\newcommand{\stopper}{\mathsf{p}}
\newcommand{\force}{\mathsf{h}}
\newcommand{\Col}{\mathsf{Col}}
\newcommand{\Buchi}{B\"uchi}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\title{Undecidability of the Alternating Parity Index on Full Binary Trees}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}

\makeatletter
\let\fulltitle\@title
\renewcommand{\@title}{\parbox{.78\textwidth}{\centering\fulltitle}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Given a regular tree language, can one decide how many priorities an
alternating parity automaton needs to recognize it? Let $J$ be any
fixed finite interval of at least three consecutive priorities, and let
the input be a nondeterministic parity automaton on full infinite
ordered binary trees over two letters. Deciding whether its language has an
alternating automaton with priorities in $J$ is complete for the
recursively enumerable sets under computable many-one reductions.
Leaving the starting parity open does not help: for every $n\ge3$,
given alternating presentations in both $[0,n]$ and $[1,n+1]$, it is
undecidable whether $n$ priorities suffice (in particular, whether
three suffice when four are given).

We encode a regular invariant of a machine computation by two tests
with prescribed answers on part of their domain. The reduction fixes a
total language in advance by letting those answers predict Adam's moves
in a parity game, so every valid choice yields the same language.
Conversely, if no such pair of $J$-tests exists, two shared strategy
certificates compare the state answers of any proposed $J$-recognizer
on four side trees simultaneously and force it to decide a game of
index $J+1$ in $J$, contrary to strictness.

Given an alternating $J$-automaton for an increasing language,
deciding whether an equivalent $J$-automaton can read the input bit
only positively is also recursively enumerable complete. For any
$3\le n<m$, we construct an ordinary $n$-priority presentation and an
equivalent positive $m$-priority presentation of a language whose
ordinary minimum is $n$. Even under the promise that the positive
minimum belongs to $\{n,m\}$, it is undecidable which value occurs.
Both completeness results and both gaps extend to the modal
$\mu$-calculus with a common dependency-respecting priority interval,
even on finite Kripke structures with one relation and outdegree at
most two.
\end{abstract}

\section{The index question}\label{sec:intro}

Suppose an alternating automaton on infinite binary trees uses
priorities $0,1,2,3$. Can an equivalent one use just $0,1,2$ if we
allow it as many states as it needs?

Strictness of the Rabin--Mostowski hierarchy tells us that there are
languages for which the extra priority is indispensable, yet leaves
open how to recognize them from a given automaton. We show that even
this four-versus-three instance of the alternating index problem is
undecidable.

A priority interval bounds the parity condition of an automaton while
leaving the size of its finite control unrestricted. For an interval
$J=[i,j]\subseteq\mathbb N$ write $|J|=j-i+1$ and $J+1=[i+1,j+1]$.
We use the maximum-even convention. On an infinite play Eve wins if
the largest priority occurring infinitely often is even. A \emph{$J$-test}
is a finite alternating parity tree automaton whose priorities belong to
$J$. It may leave priorities unused and may send several obligations to
the same child. A \emph{$J$-language} is a language recognized by such a
test.

\begin{mainthm}
Fix any finite interval $J$ of at least three consecutive priorities.
Given a nondeterministic parity tree automaton over a two-letter alphabet
on full infinite ordered binary trees, deciding whether its language is
a $J$-language is complete for the recursively enumerable sets under
computable many-one reductions. This holds in particular for $J=[0,2]$.
\end{mainthm}

Consider a tree with a hole in place of one subtree. In a deterministic
run the path to the hole determines the state in which the automaton
enters it, if it enters at all. The same observation applies to game
automata, where each direction occurs at most once in a transition.
Facchini, Murlak and Skrzypczak~\cite[Section~5]{FMS} used this
restriction to extend the pattern method for deterministic automata
and to decide the alternating index for game-automaton inputs.

When a transition is a disjunction of two moves to the same child,
the language required of that child becomes a union, whose index can
depend on how the two languages fit together. Here is a two-letter
variant of the example in~\cite[Section~3]{FMS}. On trees labelled
by $\Dir$ let $P_i$ say that the leftmost branch contains infinitely
many occurrences of $i$. Interchanging
the letters shows that $P_0$ and $P_1$ have the same index. Yet
\[
 P_0\cup\overline{P_0}=\Tree_{\Dir},
 \qquad
 P_1\cup\overline{P_0}=P_1 .
\]
Indeed, finitely many zeros imply infinitely many ones. The first
union is the whole space. The second is neither open nor closed,
since any finite prefix admits both an all-zero and an all-one
continuation of the leftmost branch. It therefore requires more
than one priority (Section~\ref{sec:small}).

For a fixed automaton $B$ there is a useful substitute for the index
at the hole. As with the subtree types of~\cite[Section~7]{FMS}, we
record the set $\Win_B(t)$ of states from which $B$ accepts the subtree
$t$. Here we require only inclusion rather than equality: if a
replacement enlarges this set, Eve can follow her old winning strategy
up to the hole and then switch to a winning strategy on the replacement
from the entering state. This one-sided substitution property will
suffice, including for simultaneous replacements.

Even a nondeterministic input can impose different obligations on
one child through two alternative pairs of moves, with no restriction
on its priorities. The proposed $J$-test may use arbitrary alternating
transitions and any finite number of states, and must agree with the
input on \emph{every} tree, including malformed encodings. The Main
Theorem settles the alternating tree index problem for every interval
of width at least three, extends directly to alternating input, and
rules out a uniform decision procedure; Section~\ref{sec:related}
compares it with the parameterized logic setting of~\cite{KNPS}.

Leaving the starting parity open does not restore decidability. For
each $n\ge3$ we can supply alternating presentations in \emph{both}
$[0,n]$ and $[1,n+1]$, yet it is undecidable whether the minimum is
$n$ or $n+1$ (Corollary~\ref{cor:gap}). For $n=3$ the first
presentation is just the input of our opening question.

\subsection{Structure of the reduction}

Given a deterministic machine $M$ and an interval $J$ of width at
least three, we shall construct a regular language $L_M$ which has
a $J$-test precisely when $M$ halts on blank input. The first step
uses only finite words.

\paragraph{Two counters.}
In the word representing a machine configuration we record the
elapsed time twice, in two unary fields which grow together. We ask for
a regular set of words containing the initial configurations, avoiding
the errors and constant on every connected component of the graph
of steps. If $M$ halts, a single bound suffices for both counts on every
computation from an initial configuration. Because each backward
ordinary machine step decreases both counts, the same bound controls
the distance back to any predecessor of a reached terminal, yielding
a regular invariant.

If $M$ runs forever, then for every $n$ some bounded start reaches
counts $(n,n)$ with spare capacity. Given any deterministic automaton
for the invariant with $m$ states, choosing $n>m$ forces a repeated
state while reading the first counter; deleting the loop leaves the
word accepted while making the counts unequal, so checking steps can
now reach an error. The shortened configuration need never have been
visited, which is why the invariant must respect \emph{every} edge.

\paragraph{From edges to a partition.}
If two upward sets partition a domain, two elements with a common
upper bound in that domain must lie in the same class. We give each
vertex two tagged copies and place an edge word above the appropriate
copies of its endpoints (with a loop tying the two copies of each
vertex together), preventing letter-by-letter mixing of endpoints.

To make an arbitrary alternating test respect this order, we encode
each letter $s$ by a block carrying an independent $J$-game for every
letter $r$, won by Eve exactly when $r\le s$. For any given finite
family of $J$-tests---in particular, all states of two proposed
automata---strictness provides a losing game $l$ and a winning game $h$
such that every test true on $l$ is true on $h$. Using $l$ and $h$
for false and true makes every letter increase preserve positive
answers by substitution. On the resulting domain $D$ of legal
encodings, each prescribed class $S,T$ can always be separated from
the other by a $J$-test; requiring two tests to give exactly one
positive answer throughout $D$ is what forces agreement along edges.

\paragraph{From one separator to a partition.}
Complementing a single separator may shift its priorities from $J$ to
$J+1$. Instead, we embed the leaves from $D$ into well-founded terms
built by negation and two operations on games of index $J+1$, whose
arguments supply strategy bits for one player. Once those moves are
marked, a single branch witnesses failure of the strategy, so checking
it stays within $J$.

A term may allow one truth value or both, and the separator must agree
with all forced values. Consider the finite graph whose vertices are
the sets $\Win_B(t)$ for valid terms $t$, joined by inclusion. A
common upper bound between a positive and a negative term would let us
erase the marking without destroying acceptance. A shortest path need
not provide one. In Section~\ref{sec:path} we make the two
representatives follow the same sequence of comparisons, allowing
either of them to stand still; the direction of the last comparison
determines which game operation we use, deciding the unmarked
$(J+1)$-game in $J$ contrary to strictness.
The union of the components meeting the positive side and its
complement are therefore both upward closed, yielding the two $J$-tests
required for a partition.

\paragraph{Enlarging the domain to a cover.}
An exact encoding requires checking which attached games are lost as
well as which are won. Since negative queries may leave $J$, we
enlarge the domain by accepting a leaf whenever its true bits support
some legal tagged vertex. A leaf may then support vertices from both
classes of the invariant, so we allow both answers there.

\begin{samepage}
Let $U$ be the resulting $J$-language of enlarged terms and $V_0,V_1$
the disjoint regular subsets originally forced to $0,1$, respectively.
A \emph{cover} consists of two $J$-languages $X_0,X_1$ satisfying
\begin{equation}\label{eq:cover}
 X_0\cup X_1=U,\qquad V_i\subseteq X_i\setminus X_{1-i}\quad(i=0,1).
\end{equation}
\end{samepage}

\paragraph{Predicting a move.}
Outside $V_0\cup V_1$, a member of $U$ may receive either answer or
both. To use this freedom while fixing the language $L$ in advance,
we let the answers predict Adam's next move. At each of his positions
an auxiliary tree, called a \emph{side}, displays a base and two
certificate tracks. At a free position ($\free$), the base lies in $U$
and the certificate check fails, so any available prediction suffices.
When both certificates pass and the base agrees with certificate $i$,
Adam is forced in direction $i$ ($\force_i$, with base in $V_i$).
On a collision-free side, when both certificates pass but the base is
incomplete or lies outside $U$, Adam wins immediately
($\stopper$). Two exceptional values handle malformed or inconsistent
sides.

Given Eve's winning strategy and one available forecast at each free
move, the forecasts determine a unique predicted continuation from
each history reached under her strategy, whose parity a word automaton
can check. Whenever Adam departs from the prediction, Eve starts a new
run. On an odd loop he could depart at every turn and prevent any run
from seeing the infinite losing play, so we impose a path condition:
\emph{every} branch with odd recurring maximum must contain only
finitely many free moves, even if it disobeys forced moves. After the
last restart no losing play can escape detection, and the resulting
language is independent of the choice of forecasts.

\paragraph{Why share two certificates?}
Conversely, suppose a $J$-test $B$ recognizes $L$ when no cover exists.
Choosing markers $l,h$ for all states of $B$ turns the state answers
on a base-only side into $J$-tests of the base. There must be a
$u\in U$ and $t_i\in V_i$ such that both $t_0$ and $t_1$ retain all
positive answers obtained at $u$; otherwise, finite positive
conjunctions of state answers at each $u\in U$ would separate $u$ from
one prescribed class and assemble a cover.

For each $t_i$ we fix a certificate $c_i$ recording a winning strategy
for membership in $V_i$, and form the four sides below, where a dash
denotes an empty track and each arrow denotes inclusion of winning
state sets.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Letter & Base & Track $0$ & Track $1$\\
\midrule
$\free$    & $u$   & ---   & ---\\
$\stopper$ & ---   & $c_0$ & $c_1$\\
$\force_0$ & $t_0$ & $c_0$ & $c_1$\\
$\force_1$ & $t_1$ & $c_0$ & $c_1$\\
\bottomrule
\end{tabular}
\hspace{3em}
\begin{tikzpicture}[baseline={([yshift=-.5ex]current bounding box.center)},
                    every node/.style={inner sep=2pt}]
  \node (f) at (-1.55,0) {$\free$};
  \node (p) at (1.55,0) {$\stopper$};
  \node (h0) at (0,1.12) {$\force_0$};
  \node (h1) at (0,-1.12) {$\force_1$};
  \draw[->,>=stealth,semithick] (f) -- (h0);
  \draw[->,>=stealth,semithick] (f) -- (h1);
  \draw[->,>=stealth,semithick] (p) -- (h0);
  \draw[->,>=stealth,semithick] (p) -- (h1);
\end{tikzpicture}
\end{center}
From $\free$ to $\force_i$ we pass from $u$ to $t_i$ and add both
certificates; from $\stopper$ we merely fill in the base, replacing
copies of $l$ by $h$. Using two separate witnesses for $\stopper$,
one per comparison, would not yield a single transition for $\stopper$.
Keeping the \emph{same} $c_0,c_1$ in the last three rows forces all
four transition implications $\delta_b\Rightarrow\delta_{\force_i}$
($b\in\{\free,\stopper\}$, $i=0,1$) after block contraction.
Replacing each Adam transition by $\delta_{\free}\lor\delta_{\stopper}$
then sandwiches a new $J$-test between Eve's winning strategies and
Adam's forced wins, recognizing the game language of index $J+1$ in
$J$ contrary to strictness.

The two directions can be read as follows, with each arrow denoting an
implication about existence for the constructed instance.
\[
\begin{aligned}
 M\text{ halts}&\ \Longrightarrow\ \text{regular invariant}
 \ \Longrightarrow\ \text{partition}\\
 &\ \Longrightarrow\ \text{cover}
 \ \Longrightarrow\ L\text{ has a }J\text{-test},\\
 L\text{ has a }J\text{-test}&\ \Longrightarrow\ \text{cover}
 \ \Longrightarrow\ \text{separator}
 \ \Longrightarrow\ \text{partition}\\
 &\ \Longrightarrow\ \text{regular invariant}
 \ \Longrightarrow\ M\text{ halts}.
\end{aligned}
\]
Only $M$ and $J$ enter the effective construction. In the forward
direction a halting bound proves existence. In the converse each
marker pair depends on the tests, and the four sides may depend on
$B$ but then work for every decorated game.

After the preliminaries in Sections~\ref{sec:games} and~\ref{sec:present},
Sections~\ref{sec:words}--\ref{sec:cover} establish the cover problem.
To see how a cover is used one can go directly from \eqref{eq:cover}
to the prediction game in Section~\ref{sec:prediction}.
Section~\ref{sec:decoder} constructs the sides, and Section~\ref{sec:total}
combines the two arguments and passes to the binary coding $L_M$ of $L$.

\subsection{Positive recognition and the cost of positivity}

Suppose that changing any collection of input bits from $0$ to $1$
preserves acceptance. Requiring the automaton to use that bit only
positively without enlarging its priority interval raises a second
decision problem.

With no index constraint, a nondeterministic automaton can guess
a smaller or equal letter once per node and thus witness a single
smaller or equal accepted tree. But the passage to nondeterminism
may cost priorities. Theorem~\ref{thm:positive} gives a positive
equivalent in the same interval for widths one and two. For every
fixed interval of width at least three the question is recursively
enumerable complete, even given an ordinary test in that interval.

In our reduction we expose the game outcomes supplying the side
bits. At a free move an ordinary test can read zeros to establish
failure of the certificate check---either by detecting a missing
letter or by witnessing a bad trace---and can then offer both
predictions. A positive test can witness a bad trace, but cannot in
general detect a missing certificate letter.

How much can positivity cost? For any fixed $3\le n<m$ we can supply
an ordinary presentation with $n$ priorities and a positive one with
$m$. The ordinary minimum is $n$, yet it is undecidable whether the
positive minimum is $n$ or $m$ (Theorem~\ref{thm:cost}). To keep
the ordinary minimum fixed while raising the index of the games,
we must also expose the bits encoding the finite words at the leaves.
Otherwise even the ordinary test would have to solve those games.
The price is that a positive test can see when a certificate omits
a displayed bit but need not see the reverse discrepancy. An invariant
which exists for every machine, though it may have no finite-state
implementation, makes this one-sided comparison sufficient.

\subsection{Consequences for the modal \texorpdfstring{$\mu$}{mu}-calculus}

On full binary trees with named successors the translations in
Section~\ref{sec:modal} preserve a common interval of priorities for the
fixed-point binders, subject to the dependency inequalities
(Proposition~\ref{prop:modal}). In the family of Corollary~\ref{cor:gap},
minimizing the largest number of blocks of like binders on a dependency
chain gives $n$ in \emph{both} cases. What is undecidable is whether
all binders can share an interval of width $n$.

Two existential queries about the same argument can succeed at
different successors of a Kripke structure. In Section~\ref{sec:frames}
we aggregate answers over all realizations of a direction. When the
machine halts, the cover selects a unique allowed bit on each valid
term, even one admitting both bits, and at least one on each enlarged
term.
Finite chains then encode the labels and directions. Both completeness
results and both gaps hold with a single relation, even on finite
structures of outdegree at most two.
The ordinary problem needs no proposition letters, and the positive
problem needs only one. At outdegree at most one either two-priority
interval suffices, also for positive recognition of monotone properties.

\subsection{Relation to earlier work}\label{sec:related}

Rabin's theorem on the monadic second-order theory of the infinite
binary tree~\cite{Rabin} gives decidability of equivalence for regular
tree languages. Thus we can check any proposed automaton. For a game
automaton as input, the classification in~\cite{FMS} also lets us rule
out all proposals in a given interval at once. Our input transitions
may repeat directions, and so may those of the automaton we seek.

The priority convention of the Rabin--Mostowski hierarchy goes back
to Mostowski's standard form at the 1984 Symposium on Computation
Theory~\cite{Mostowski}. Niwi\'nski and Walukiewicz related the
deterministic word hierarchy to the nondeterministic hierarchy for
trees satisfying a word condition on every path~\cite{NWpath}, and
computed the nondeterministic index for deterministic tree
languages~\cite{NW}. For fixed-point and game semantics we refer to
Arnold and Niwi\'nski~\cite{AN}. Bradfield~\cite{Bradfield} proved
strictness of the modal $\mu$-calculus alternation hierarchy. We give
the form of Arnold's diagonal argument on binary trees~\cite{Arnold}
distinguishing opposite orientations of the same width.

Clemente and Skrzypczak~\cite[Theorem~1]{CS} decide separation by
deterministic automata and by game automata, also with a specified
set of priorities. In Theorem~\ref{thm:separation} the separator may
be any alternating $J$-test.
Arnold, Michalewski and Niwi\'nski~\cite[Theorem~16]{AMN} exhibit
disjoint tree languages at each alternating level $\Sigma_n$, $n\ge2$,
with no $\Delta_n$ separator. Here we need a family in which
\emph{existence} of a separator at one specified index encodes
halting. We then have to recover the choices left to a separator
from an automaton for a language specified on every tree.

Kuperberg, Niwi\'nski, Parys and Skrzypczak~\cite[Theorem~7.1,
Section~8]{KNPS} proved undecidability over trees for monadic
second-order logic extended with deterministic and nondeterministic
index quantifiers using parameters (already for a deterministic safety
quantifier), while isolating a single parameter-free application as
the core question. In our alternating analogue, no parameters are
present: the decorations and game bits all reside inside one varying
input tree handled by a single finite automaton.

Barcel\'o, Figueira and Morvan~\cite[Section~4]{BFM} augment machine
configurations with two unary strings $a^n$ and $b^n$ of equal length
that grow together. They use two tagged copies of each configuration
to reduce regularity of the reachable set to regular graph colouring.
Cuvelier and Morvan~\cite[Lemma~5.4]{CM} prove that separating two
vertices of an automatic graph by a regular union of components is
hard for the recursively enumerable sets. Padding gives the
length-preserving invariant problem used here. Section~\ref{sec:words}
gives both the deduction and a direct construction. The latter also
bounds the halting time in terms of a separator in
Section~\ref{sec:independent}.

For \emph{nondeterministic output}, Colcombet and L\"oding~\cite{CL}
reduce index feasibility to uniform universality for distance-parity
automata. Idir and Lehtinen~\cite[Theorem~1]{IL} characterize it by a
uniform bound in games on a guidable input. For guidable \emph{output} the
problem was solved by Niwi\'nski and Skrzypczak~\cite[Theorem~12]{NS}.

Our preprint~\cite{PW} gives a decision procedure for
nondeterministic feasibility. Its treatment of separation likewise
requires a nondeterministic separator. In~\cite{PWcost} the question
is whether a single bound suffices on all trees for a given automaton
with a finite list of counters. Here the search ranges over all
alternating transition systems in the interval. Our completeness
proofs use neither decision procedure.
The conversion to nondeterministic \emph{input} below has no constraint
on the resulting priorities.

Lehtinen and Quickert~\cite{LQ} decide $\Sigma_2^\mu$ definability
for $\Pi_2^\mu$ input. Theorem~\ref{thm:frames} permits unrestricted
input and concerns all target intervals of width at least three.
Restricting the models can change the hierarchy itself. Lehtinen
and Lhote~\cite{LL} obtain collapses on classes of unordered trees
of bounded Cantor--Bendixson rank. Our trees are full and binary,
with unrestricted labelling.

Fontaine and Venema~\cite[Theorem~4.5, Definition~4.8 and
Proposition~4.10]{FV} give a positive formula for every modal
$\mu$-calculus formula monotone in a proposition letter. Their
positive rewriting of an already disjunctive automaton keeps its
priorities. For general input the proof first passes to disjunctive
form, with no guarantee of preserving the index. See also the
coalgebraic Lyndon theorem of Enqvist and
Venema~\cite[Theorem~5.4]{EV}. Kuperberg~\cite[Theorem~6.1]{K}
proves undecidability of positive first-order definability for regular
languages of finite words. Our question concerns infinite trees and
asks to preserve a given priority interval, even when an ordinary
test in that interval is supplied. Theorem~\ref{thm:cost} rules out
even a bound on the index of a positive equivalent as a function of
the ordinary index alone.

\section{Parity games and two game facts}\label{sec:games}

Strictness will give us two facts. A $J$-test cannot decide the
winner of a game of index $J+1$, the opposite orientation of the same
width. Yet for any finite family of $J$-tests on games of index $J$,
we can replace a suitably chosen loss by a win while preserving every
positive answer. This will let us encode an ordered alphabet by games.

Let $\Tree_\Sigma=\Sigma^{\Dir^*}$ for a finite nonempty alphabet
$\Sigma$. The root is the empty word $\varepsilon$, and the children
of $u$ are $u0,u1$. We write $t|_u(v)=t(uv)$. In a game arena each vertex of
a directed graph has a priority from a finite set and an owner,
Eve or Adam, who chooses the next vertex. A strategy may depend on
the whole finite history, a positional strategy only on the current
vertex. Prescribed terminal outcomes are allowed, equivalently
represented by absorbing loops of the winning parity.

\subsection{Positional determinacy}

We recall the attractor argument for infinite arenas~\cite{Zielonka}.
We allow arbitrary branching, as we shall need it on Kripke structures
in Section~\ref{sec:frames}. In a total arena each player has one
positional strategy winning simultaneously on that player's winning
region, and the two regions partition the arena.

\begin{proof}
The attractor of a target $T$ for player $p$ is obtained by starting
with $T$ and adding at each successor stage the $p$-vertices with
at least one successor already in the set and the other vertices with
all successors in it. At limits we take unions. Since the arena is a
set, the increasing sequence stabilizes. A vertex's rank is the first
stage at which it enters. Until $T$ is reached, player $p$ can force
a strict decrease in rank at each step, so $T$ is reached in finite
time. Outside the attractor $p$ has no move into it and the
opponent has a move staying outside. This complement induces a total
subarena.

We argue by induction on the number of distinct priorities, starting
with the empty arena. Let $p$ be the player favoured by the highest
priority $d$ and write $\bar p$ for the opponent. In the current
arena $S$ we form the $p$-attractor $A$ of its vertices of priority
$d$ and solve $S\setminus A$ by induction. If the winning region $Z$
of $\bar p$ there is nonempty, $\bar p$ can win from $Z$ in $S$ too.
Indeed, the strategy in the subarena stays in $Z$, since allowing
a move to a position won by $p$ would contradict winning, and $p$
cannot move out of the subarena. We may therefore remove the whole
$\bar p$-attractor of $Z$ in $S$ permanently and repeat.

At a limit stage we close the union of the previously deleted layers
under the $\bar p$-attractor in the original arena. We remove this
closure, recording its new vertices as a further layer.
This extra step matters for infinite branching. A $p$-vertex may lose
its last available choices at a limit without losing all of them at
any earlier stage. After closure the survivors form a total subarena,
closed under all moves of $\bar p$. The same invariant holds after
each successor deletion by the attractor rule.

Nonempty successor deletions must stop by cardinality. On a successor
layer $\bar p$ uses the attracting strategy and then the strategy on
$Z$. A move outside the arena of that stage enters an earlier layer.
On the extra part of a limit layer the attracting strategy reaches
an earlier layer in finite time. A play can change layers only finitely
often by well-foundedness of the ordinals. Thus the combined positional
strategy wins on the whole deleted region.

On the final surviving arena $p$ wins the entire lower game.
Player $p$ follows the lower strategy outside $A$ and attracts to
priority $d$ inside $A$, choosing any surviving successor at a target
vertex owned by $p$. Infinitely many visits to $A$ entail infinitely
many visits to $d$. Otherwise the lower strategy wins the tail.
These positional choices on disjoint regions prove the assertion.
\end{proof}

\subsection{Evaluation and game languages}

An alternating parity tree automaton has a finite set $Q$ of states,
an initial state $q_*$, a priority map $\Omega$, and for each state $q$
and symbol $s$ a finite positive Boolean formula $\delta(q,s)$ in atoms
$(e,r)\in\Dir\times Q$. At $(u,q)$ the priority is $\Omega(q)$.
On the formula for $t(u)$, Eve chooses at disjunctions and Adam at
conjunctions. Constants $\good,\bad$ give wins to Eve and Adam,
respectively. An atom $(e,r)$ continues at $(ue,r)$. Repeating a
state priority during formula evaluation has no effect.
Acceptance means an Eve win from $(\varepsilon,q_*)$.

Different plays may reach the same subtree $t$ in different states. For
substitution we record its type relative to $B$, namely the set
of \emph{all} states from which $B$ accepts it,
\[
 \Win_B(t)=\{q\in Q:\text{Eve wins on }t\text{ from state }q
                    \text{ of }B\}.
\]
A nondeterministic parity tree automaton (NPTA) has a disjunction of
pairs $(0,r_0)\land(1,r_1)$ at each transition. Equivalently, it accepts
by a labelling of the input nodes with states starting at $q_*$, choosing
one permitted pair at every node and meeting the parity condition on
every branch. A language recognized by a finite parity tree automaton
is called regular. Section~\ref{sec:present} shows that either input
model gives the same regular languages.

Priorities may equally well be placed on moves. In one direction we
attach the source priority to each outgoing atom. In the other we
store the last move priority in the successor state, giving the initial
state any allowed priority. The finite prefix makes no difference to
the parity outcome. Both constants can be implemented by sinks whenever both
parities are available. For several tests in a common interval one can
form any finite positive Boolean combination by combining their initial
move formulas at the same root, using disjoint successor controls.
An infinite play enters just one component.

For a lower bound it is useful to have a language whose evaluation
game is already written on the input tree. For a finite interval $K$
containing both parities, a \emph{game tree} is a tree over
$\{\Ev,\Ad\}\times K$, giving the owner and priority at each node.
Let $W(K)$ consist of the games won by Eve. A single control with
move priorities suffices for a $K$-test of $W(K)$. It emits the current
priority and takes the disjunction of the two directions at $\Ev$,
their conjunction at $\Ad$.

\begin{lemma}[Strictness]\label{lem:strict}
For $J$ containing both parities and $I=J+1$, the language $W(I)$
has no $J$-test.
\end{lemma}

\begin{proof}
Suppose such a test exists. Its evaluation on $t$, with priorities
on states, unfolds to a $J$-game $s(t)$. We realize each finite
choice by binary choices of the same player, duplicating options
as needed. A forced move has two copies of its continuation. The
whole finite piece carries the state priority, and a terminal result
leads to a constant infinite game of the appropriate parity.
Strategies translate in both directions by following
the finite choices, fixing a copy when a choice was duplicated. On an
infinite sequence of steps, repeating a priority within each finite
piece preserves the largest recurring priority. Thus $s(t)$ and $t$
have the same winner.

Every piece consumes at least one output level before inspecting an
input child. With the root at level zero, the output through level $n$
is determined by the input through level $n$. Indeed a route of length
$n$ has descended in the input at most $n$ times, and the next piece
is determined by the current state and symbol.

Exchanging the owners of $s(t)$ and adding one to each priority
gives, by determinacy, an $I$-game with the opposite winner. To
diagonalize we need one level of delay. Let $r(t)$ have a fixed
$I$-root above two copies of this last game. Its winner is still
opposite to that of $t$, but level $n+1$ depends only on the input
through level $n$. Starting with the constant root, we construct
$t$ level by level. Having fixed its first $n+1$ levels we copy
level $n+1$ of $r$ on any extension of the prefix. By the dependence
just proved the choice of extension is immaterial. This gives
$t=r(t)$, an impossibility.
\end{proof}

A single test may distinguish a particular loss from a particular win,
yet no finite family of $J$-tests can witness a drop from true to false
on every replacement of a loss by a win. The next lemma supplies one
pair of games defeating the entire family simultaneously.

\begin{lemma}[Simultaneous game bits]\label{lem:pair}
For any finite family of $J$-tests on game trees there is one pair
$(l,h)$ with $l\notin W(J)$ and $h\in W(J)$ such that every test true
on $l$ is true on $h$. We may include all states of all the machines
as tests.
\end{lemma}

\begin{proof}
Write $v(t)$ for the set of indices of the tests $B_k$ true on $t$.
If no such pair existed, the positive combination
\[
 \bigvee_{s\in\{v(t):\,t\notin W(J)\}}\ \bigwedge_{k\in s} B_k
\]
would accept every losing game and no winning game. This is a finite
disjunction since there are only finitely many vectors. Exchanging
owners and subtracting one from the priorities of an $I$-game gives
a $J$-game which is losing precisely when the original game is winning.
Pulling the combination back by this letter map contradicts
Lemma~\ref{lem:strict}. Taking each state in turn as initial gives
the last assertion.
\end{proof}

\paragraph{Substitution at disjoint addresses.}
Suppose a tree is changed at any family of pairwise incomparable
addresses, and at each replacement the old winning state set of $B$
is included in the new one. Then the same inclusion holds at the root.
Indeed, Eve can follow her old winning strategy until play first enters
a changed subtree. The entering state wins on the old subtree, as
witnessed by the suffix of the strategy, and so she has a winning
strategy from that state on the replacement. A play meeting no
replacement is unchanged. This works for infinitely many replacements at once.
In particular any collection of disjoint copies of $l$ can be changed
to $h$ for the whole family in Lemma~\ref{lem:pair}. No monotonicity
on arbitrary trees is assumed.

\section{Finite games and effective presentations}\label{sec:present}

Our input presentations may use as many priorities as needed.
In analysing a proposed recognizer, however, we must stay within
its interval even when contracting a whole finite game to one move.
We treat contraction first. Readers familiar with the conversion to
nondeterministic tree automata may go from Section~\ref{sec:blocks}
directly to Section~\ref{sec:enumerate}.

\subsection{Formulas, blocks and recursive calls}\label{sec:blocks}

Complementation exchanges the owners and terminal outcomes of an
alternating test and adds one to the priorities. This reverses the
winner of every play, and the game is determined. A strictly increasing renaming
preserving parity on the priorities in use leaves the language unchanged.
In particular, after two dualizations one can subtract two. Thus
unrestricted regular languages are effectively closed under all Boolean
operations. At a fixed interval we use positive combinations unless
the specified dual priorities also fit.

Two routes to the same state and direction may have different effects
when repeated infinitely often. In a bounded finite game of choices
ending in constants or exits, we therefore record at each exit the
continuing direction, the state and a colour, the maximum priority
on the route. We count the departing state and leave the next block's
entry state to the next route. For each local Eve strategy $\sigma$
allowing no losing terminal reply, let $E_\sigma$ be the set of all
its possible exits. The equivalent transition is
\begin{equation}\label{eq:collapse}
       \bigvee_\sigma\ \bigwedge_{z\in E_\sigma} z .
\end{equation}
An empty conjunction is true and an empty disjunction false. Eve can
announce a strategy and let Adam select any exit he can realize.
Conversely she can carry out the strategy witnessing a chosen clause.
If subsequent choices depend on the history, a witnessing route for
the selected exit supplies it.
On an infinite concatenation of nonempty finite routes the largest
recurring route maximum equals the largest recurring priority.
Indeed priorities above the latter occur in only finitely many routes
and that priority occurs in infinitely many. This proves both simulations
and in particular justifies disjunctive normal form for ordinary moves.

For a fixed finite block of an input tree, the continuing addresses
play the role of directions in the simulated tree. Other leaves can
start fixed side trees. Since there is no return to the block, an
entry into a side tree may be replaced by the answer from the entering
state. Before evaluation we can treat these answers as additional
Boolean variables in the local game. The formula is positive in all of them
for \emph{every} valuation of the continuing atoms, including assignments
that no tree realizes. Routes to the same state and direction with
different maxima have distinct atoms, as needed in Section~\ref{sec:total}.

For finitely many mutually recursive tests whose calls descend to
proper descendants, the union of their controls suffices. Bounded
navigation carries the least priority, and each simulated step retains
its intended move priority. If a play makes finitely many calls, its
tail is determined by the last component. To forbid infinitely many
calls on any path we can run a separate universal check, emitting a
lower even priority on ordinary steps and a higher odd priority on
calls. A path staying forever in a game skeleton after its last call
passes this check. Permanent tests on side trees can then use their
own priorities. Every interval of length
at least three contains both an odd-even pair in increasing order
(a \Buchi{} pair) and an even-odd pair (a co-\Buchi{} pair).

With a finite product alphabet each control reads its own projection.
To test a smaller alphabet we fix the unused coordinates.
Inserting an argument in a tree retains its entire subtree unless a
projection is explicitly specified.

\subsection{From alternation to a nondeterministic input}

To construct the unrestricted input automaton we shall guess Eve's
choices once at each node. Let $A$ have state priorities. By disjunctive
normal form and the use of sinks we may assume a nonempty list of
nonempty clauses for every state and symbol. A positional strategy for
Eve specifies a table at each node, one clause for every state there.
A nondeterministic tree automaton guesses this whole table before the
choice of direction. Thus all obligations at the same child see the
same label and table.

For direction $e$ the table gives a relation $R_e\subseteq Q\times Q$,
where $(q,r)\in R_e$ if the clause at $q$ contains $(e,r)$. Each branch
now carries a word $R_0',R_1',\ldots$ of relations selected by its
successive directions. Call the word bad if there is a sequence
$q_0=q_*,q_1,\ldots$ with $(q_k,q_{k+1})\in R_k'$ for every $k$ and
with odd largest recurring $\Omega(q_k)$. All branches avoid bad words
exactly when the tables win. Positional determinacy supplies such tables
for every accepted input.

To recognize bad words, a nondeterministic \Buchi{} word automaton
follows one state path and guesses an odd ceiling together with a
cutoff. From the cutoff onwards it forbids larger source priorities
and marks precisely the transitions at equality. An accepting run must
take infinitely many marked transitions, so its recurring maximum is
the guessed odd priority. Conversely, on a bad path the automaton can
commit to that priority after the last larger one. Waiting forever
fails. An even ceiling gives the analogous test for even maximum
recurrence. On the tree we need to rule out bad traces on \emph{every}
branch, for which we next give a deterministic parity test of the
complement of a \Buchi{} word language.

\subsection{A named-tree determinization}\label{sec:safra}

In the following construction, after Safra~\cite{Safra}, the word
automaton has $m$ states and one initial state. A configuration is a finite
ordered rooted tree of nonempty subsets of these states. Siblings are
disjoint, and the union of the children is a proper subset of the
parent label. Each vertex thus has a private state, distinct from those
private to all other vertices. Hence at most $m$ vertices occur and we
can give them distinct names in $\{1,\ldots,m\}$. The initial tree is
a singleton root containing the initial state. The empty tree is also
allowed and remains empty.

On reading one letter the tree changes as follows.
\begin{enumerate}
\item Each old label is replaced by its set of successors. A new
youngest child at each old vertex receives the successors reached
by marked transitions from the old label.
\item From the root down, we retain each state in the oldest sibling
carrying it and erase it throughout younger sibling subtrees.
Empty vertices disappear with their descendants.
\item A vertex covered by its children turns green and loses all
its descendants. Only green events at surviving vertices count.
Surviving old vertices retain their names. Every name not retained
counts as deleted, even if unused or immediately reused. Surviving
new vertices receive distinct free names in a fixed order.
\end{enumerate}
These operations restore the invariants. Children remain subsets of
their parents, and clearing a covered vertex leaves its own nonempty
label unchanged. New children need names only after pruning.

\begin{fact}
There is an accepting word run if and only if some name is eventually
never deleted and is green infinitely often.
\end{fact}

\begin{proof}
An accepting run can be followed in the root label. Suppose that a
persistent vertex carries the run from some time on and turns green
only finitely often. On a suffix without such events, a later marked
transition puts the run in a child, possibly an older sibling of the
new child. Afterwards it stays in that child or moves to an older one.
Clearing a green child preserves the child's own label. An ancestor
cannot clear the persistent vertex, and the vertex no longer clears its
children. Each transfer goes to a child older than the previous one,
and all new children are youngest. Eventually a persistent child
therefore carries the run. Descending in this way must terminate,
since $m+1$ nested persistent vertices would eventually coexist. The
last vertex is green infinitely often.

Conversely, consider successive green times of a vertex whose name
eventually persists. Each state in its label at the later time descends
from a state in the earlier label along a path with a marked transition.
Indeed, the earlier event cleared all children, and immediately before
the later clearing they cover the label. We can trace the state back
through a covering child to its creation by a marked transition, then
through the parent to the earlier time. Pruning only removes possibilities.
Every retained state is reachable from the initial state. Tracing
backwards through arbitrarily many successive intervals therefore gives
finite runs with a mark in every completed interval. Their prefixes
form a finitely branching tree of unbounded height. By always choosing
a child with unbounded remaining lengths we obtain an infinite run
with a mark in each interval, as required.
\end{proof}

To turn the condition on names into a parity condition we order them
from least to most recently deleted, initially in numerical order.
In the old order let $i$ be the first position, starting at $1$, with
a deletion or green event. For the \emph{complement} the output is
\[
 \begin{cases}
  2(m-i+1)   &\text{for a deletion at }i,\\
  2(m-i+1)-1 &\text{for green alone at }i,\\
  0          &\text{if no event occurs}.
 \end{cases}
\]
All deleted names move to the end in their former relative order.
Eventually the finitely deleted names form a fixed initial segment.
If one of them is green infinitely often, the first such name determines
an odd recurring maximum. Otherwise this segment eventually has no
events. If it is proper, the next position sees infinitely many
deletions, since each occupant stays first among the remaining names
until deleted and is eventually deleted. A deletion there dominates
green there and all later events. If the segment is the whole list,
the eventual output is zero. These are exactly the required even cases.

We can now propagate the deterministic word control to each child
using the corresponding relation of the guessed table, storing the
emitted priority one step late. The table guess and this pair of
updates are ordinary NPTA transitions, which completes the effective
conversion for arbitrary alternating automata.

\subsection{Emptiness, equivalence and enumeration}\label{sec:enumerate}

A state bound is unnecessary for semidecision if we can check each
candidate. By Boolean closure this reduces to emptiness for an NPTA.

In the finite nonemptiness game Eve chooses a letter and a legal
transition from the current state and Adam selects a direction. A
winning strategy for Eve unfolds to a tree and a run. Conversely,
an accepted tree with a run gives a winning strategy using the
direction history. The attractor algorithm terminates
on finite arenas. Equivalently one can enumerate positional strategies
and test the possible recurring cycles. A positional witness unfolds
a finite labelled graph, giving a regular tree in every nonempty regular
language. In particular we can choose regular $l,h$ in
Lemma~\ref{lem:pair} by fixing the realized vectors and the game
outcomes and using Boolean operations.

Boolean closure and nonemptiness now decide inclusion and equivalence.
Enumerating finite $J$-tests and checking equivalence semidecides the
index problem. The same holds for tuples of tests subject to regular
inclusions or exclusions.

\subsection{What happens below three priorities}\label{sec:small}

With the terminal convention of Section~\ref{sec:games}, an even
singleton gives precisely the closed regular languages in the topology
of finite prefixes. Indeed, rejection then requires Adam to force a
losing terminal. His strategy tree up to that terminal is finitely
branching with no infinite branch, hence finite. This gives an open
neighbourhood of rejected trees. Conversely, given an NPTA for $L$,
we retain just the states from which some tree is accepted and the
transitions among them. If the initial state is lost, $\bad$ suffices.
Otherwise we make all priorities even. A run certifies that
every finite prefix extends
to a member of $L$, by grafting accepted trees at its frontier. In
the other direction such extensions give partial runs of arbitrary
depth, and finite branching gives a run. Thus the new language is
the closure of $L$. Equivalence decides closedness. Duality gives the
odd singleton case for open languages.

For $[1,2]$, alternating feasibility is exactly nondeterministic
\Buchi{} feasibility. We recall the breakpoint argument in our
convention (see also~\cite[p.~221]{CKLV}). As before the automaton
guesses Eve's tables. Along each branch it maintains the current set
$S$ of reachable states and a subset $O$ still owing a visit to a
state of priority $2$, initially $(S,O)=(\{q_*\},\varnothing)$.
Writing $R$ for the table relation in the chosen direction and $G$
for the set of priority-$2$ states, the update is
\[
 S'=R[S],\qquad O'=R[T]\setminus G,\qquad
 T=\begin{cases} S & O=\varnothing,\\ O & O\ne\varnothing.\end{cases}
\]
The acceptance condition requires $O=\varnothing$ infinitely often
on every branch. If a trace
eventually avoids $G$, the next new round can never finish. Conversely
an unfinished round gives arbitrarily long continuations avoiding
$G$ from a finite reachable set, hence an infinite bad trace. These
are nondeterministic \Buchi{} transitions, including the case of an
empty reachable set. The converse inclusion is immediate. By duality,
$[0,1]$ asks the same nondeterministic \Buchi{} question for the
complement. Thus a decision procedure for that question, in particular
the one stated in~\cite{PW}, settles both orientations. This last
inference is separate from the hardness proof for longer intervals.

\subsection{Two letters and the parity convention}\label{sec:alphabet}

The same binary coding must work in both directions for each target
interval. For a finite alphabet $\Sigma$ we choose $b\ge1$ with
$2^b\ge|\Sigma|$, a surjection $\Dir^b\to\Sigma$ and a fixed code for
each letter. A block consists of $b$ bits read along a left chain
starting at its root. The two children of the last node begin the next
two blocks, and all earlier right subtrees are ignored. Assigning surplus
codes to a fixed symbol gives a total decoding $\pi$ on binary-labelled
trees. Simulating a test along the chain, with least-priority navigation,
recognizes $\pi^{-1}(L)$ in the same interval. Conversely, we encode
each letter by its chosen code and fill ignored subtrees by constants.
By \eqref{eq:collapse} any test for $\pi^{-1}(L)$ becomes one for $L$
in the same interval. The assertion holds for each target interval
separately. An unrestricted input may be converted to an NPTA after
coding.

For the minimum-even convention on $[0,2]$ we replace $k$ by $2-k$.
In general, for a minimum-even target $[i,j]$ we choose an even $c\ge j$,
apply the maximum-even construction with $[c-j,c-i]$, and relabel
$k$ by $c-k$ in either direction. This reverses order and preserves
parity. The unrestricted input presentation has its own even constant
at least as large as every priority it uses.

\section{Word invariants and partition on a domain}\label{sec:words}

In the instances below we can always separate $S$ from $T$ in $J$,
and $T$ from $S$. The real constraint is requiring the two tests to
give exactly one positive answer between them throughout a larger
domain $D$: by including in $D$ a word for each edge of a graph we
shall force the tests to agree on the classification of its endpoints.

\begin{theorem}[Partition on a promise]\label{thm:partition}
Fix $J$ containing both parities. Given regular $S,T\subseteq D$ with
$D$ regular and $S\cap T=\varnothing$, it is recursively enumerable
complete to decide whether there are $J$-languages $C_0,C_1$ such that
\begin{equation}\label{eq:partition}
 S\subseteq C_0,\quad T\subseteq C_1,\quad
 D\subseteq C_0\cup C_1,\quad D\cap C_0\cap C_1=\varnothing .
\end{equation}
In the reduction the finite word part has a fixed shape for each
length. Each of $S,T$ separately admits a $J$-separator from the other
in every instance.
\end{theorem}

Equivalently, a $J$-test and a $(J+1)$-test must agree on $D$,
accept $S$ and reject $T$. Indeed, complementing the second partition
test gives this formulation, and dualizing back with a shift down by
one recovers the partition. Off $D$ there is no agreement requirement.
For this theorem the arguments also work for a finite
set of priorities containing both parities, since the two game lemmas
use only the shift by one and the availability of both parities.

\subsection{A synchronous graph of configurations}

The graph will record the number of steps of a computation twice,
in successive unary fields. A finite automaton cannot in general
compare those fields, but a sequence of synchronous steps can expose
any discrepancy. We shall need both features.

Our machine $M$ is a deterministic Turing machine started blank on a
one-sided tape, with a fixed local rule at the left boundary. Halting
is already undecidable in this model. Two tracks can store cells $0,1,2,\ldots$ and
$-1,-2,\ldots$ of a two-sided tape, switching tracks at the origin.
A finite initial routine can write any fixed input and return to the
origin. A blank-input decider would thus decide halting of any described
machine on any input. A machine on a description $w$ could apply this
decision to $(w,w)$, looping on a positive answer and halting otherwise.
Its own description gives a contradiction.

A synchronous finite word automaton reads tuples of letters in lockstep.
Relations recognized this way are closed effectively under projection
by guessing the omitted letters, intersection by a product, and
complementation by keeping the subset of possible states. Reversing
all arrows and exchanging initial and final sets recognizes the reversed
words. In particular both images and inverse images of regular languages
under length-preserving synchronous relations are regular.

Let $W$ consist of ordinary configurations with three nonempty fields
and separators. The first field is a finite tape, with one head carrying
a state of $M$. Each of the two remaining fields is a word in $1^*0^*$
whose length is its capacity and whose number of ones is its value.
All capacities are independent. With mode information and delimiters
on fixed tracks, this is a regular set of words. The partial function
$f$ takes one machine
step on the bounded tape and increments both counts by changing the
first zero of each to a one. It is undefined at a halt, on overflow
of the tape or if either increment is impossible.

To see that the graph of $f$ is synchronous regular, we read the two
tapes in parallel. Away from the head the symbols must agree. A window
of at most three cells at the old head checks the write and the new
head and state. One position of delay suffices for a move to the left,
with the boundary convention checked at the delimiter. In each unary
field the two tracks show a
common initial string of ones, one pair $(0,1)$ and a common string
of zeros. The separators coincide. We may require the ordinary mode
and clear auxiliary bits by a finite check.

Let $S_0$ contain all blank initial configurations with the head at the
origin and both counts zero. To obtain a regular error set we add a
checking mode. A checking vertex keeps the entire ordinary word and
marks a prefix of the ones in each counter by an extra bit, clear at
all other positions. An ordinary vertex enters checking mode with both
prefixes empty. The only forward step in this mode extends both prefixes
by one, provided both still have a one available.
The target $T_0$ consists of the checking vertices with \emph{exactly
one} prefix exhausted. A scan records each exhaustion flag. This avoids
having to compare the lengths of two successive strings of ones by a
finite automaton.

The new vertex set $W'$ and all step relations are synchronous regular.
No step changes word length. Let $R$ contain all the steps, ordinary
and checking, in both orientations. We seek a regular $K\subseteq W'$
such that
\begin{equation}\label{eq:invariant}
 S_0\subseteq K,\qquad K\cap T_0=\varnothing,\qquad
 xRy\ \Longrightarrow\ (x\in K\iff y\in K).
\end{equation}

For general synchronous data the hardness of \eqref{eq:invariant}
already follows from Cuvelier and Morvan~\cite[Lemma~5.4]{CM}.
In their automatic graph with distinguished vertices $s,t$, we pad
each vertex $x$ with any number of copies of a fresh symbol $\#$.
Two padded copies of adjacent vertices are linked in both directions
whenever their total lengths agree. A synchronous automaton reads
padding in the shorter coordinate after that word ends and allows common
padding after both end. We require the invariant to contain all copies
of $s$ and no copies of $t$. A regular union of components lifts by
appending $\#^*$. Conversely, we retain a vertex $x$ if infinitely many
of its padded copies are accepted. This is
a regular test on $x$, since the state after $x$ determines the
eventual cycle on $\#$. Adjacent vertices agree at every sufficiently
large common total length, so this test is constant on components.

We give a direct proof for our graph because its two tally fields
will also bound the halting time in Section~\ref{sec:independent}.

\begin{fact}
Such a regular invariant exists exactly when $M$ halts.
\end{fact}

\begin{proof}
Suppose $M$ halts after $H$ steps. Each bounded start reaches an
$f$-terminal in at most $H$ steps, possibly sooner at a boundary.
The set of these terminals and its relevant predecessors are
\[
 Z=\left(\bigcup_{k=0}^{H} f^k(S_0)\right)\setminus\operatorname{dom} f,
 \qquad K_0=\bigcup_{k=0}^{H} f^{-k}(Z).
\]
Regularity of both sets follows from the synchronous constructions.
Each terminal in $Z$ has equal counts at most $H$. Since each step
increments both counts, every predecessor has equal counts too and
lies at distance at most $H$ from $Z$. Thus $K_0$ contains $S_0$ and
is closed backwards. Functionality of $f$ and terminality of $Z$ give
forward closure. Reversibility of $M$ is unnecessary.

For each member of $K_0$ we include precisely the checking vertices
with prefix lengths $(k,k)$ for feasible $0\le k\le H$. This adds only
finitely many fixed-length conditions. The two lengths change together, and checking
mode connects to ordinary mode only at $(0,0)$. Thus all edges preserve
membership, and neither prefix can be exhausted alone.

Conversely, if $M$ does not halt, then for any $n$ a sufficiently large
tape and capacities greater than $n$ allow $n$ steps. The resulting
ordinary word has $n$ ones in each counter and must belong to every
invariant containing $S_0$. For a deterministic automaton for $K$
with $m$ states we choose $n>m$, so that a state repeats during the
first string of $n$ ones. Deleting the intervening nonempty loop
leaves the rest of the word unchanged. Spare
zeros keep the shortened field nonempty, and no other field constrains
its length. This legal ordinary vertex is still accepted, but the
counts differ. In checking mode we can advance until the shorter
string is exhausted, reaching $T_0$ contrary to \eqref{eq:invariant}.
The shortened
word need never have occurred in a computation from $S_0$.
\end{proof}

\subsection{Two tagged copies of each vertex}

Two elements with a common upper bound must lie in the same class
of any partition into upward sets. We want an edge word to lie above
its endpoints without also lying above mixtures of them.

For the vertex alphabet $\Gamma$ we form a finite ordered alphabet
$\Lambda$ with two lower symbols $L_0(a),L_1(a)$ for each $a\in\Gamma$
and an upper symbol $A(a,b)$ for each pair. Its only strict comparisons
are
\[
          L_0(a)<A(a,b),\qquad L_1(b)<A(a,b).
\]
The order on words of equal length is coordinatewise. A legal lower word
is $L_i(x)$, obtained from $x\in W'$ with a \emph{single} tag $i$
throughout. A legal upper word is $A(x,y)$ for $xRy$ or $x=y\in W'$.
The latter notation always requires both words to be vertices. All
these sets are regular. Precisely $L_0(x)$ and $L_1(y)$ are legal lower
words below $A(x,y)$. The tag prevents mixing endpoints independently
at different coordinates. The loop words $A(x,x)$ connect the two
copies of every vertex. Both copies of $S_0$ and of $T_0$ are labelled
on the respective sides.

Given a regular invariant $K$, we take the upward closures of the
tagged lower words of $K$ and of $W'\setminus K$. Both languages are
regular by projection of the letterwise comparison. They cover all
legal words and do not overlap there, since the endpoints
of each edge have the same membership. Conversely, two upward tests
partitioning the legal words and respecting the labels must assign
the same class to any two comparable legal words. The loops identify
the tags and the edge words identify the endpoint classes. Restricting
the first test to tag zero and removing the tag gives an invariant,
regular whenever the tests are regular.

\subsection{Independent game bits}\label{sec:wordtrees}

A test reading the letters of $\Lambda$ directly need not respect
their order. If games supply the bits of each principal downset,
Lemma~\ref{lem:pair} lets us realize an increase of letters by
substitutions preserving positive answers.

A word runs down a distinguished branch as a finite sequence of blocks
ending at a visible stop. Each block is a complete binary tree of
fixed depth $b\ge1$ with $2^b\ge|\Lambda|+1$. We reserve one leaf
for the continuation and one for each $r\in\Lambda$ for an independent
$J$-game. The bit at $r$ is true if its game belongs to $W(J)$.
For a letter $s$ the set of true bits must be exactly
\[
                 {\downarrow}s=\{r\in\Lambda:r\le s\}.
\]
We fix internal labels, unused subtrees and a constant tree with a
distinct root symbol at the stop. A product alphabet carries block
tags and game letters, with unused coordinates fixed.
The parsing and all addresses are independent of the encoded letter.

Let $D$ be all encodings of legal words and $S,T$ the encodings of
the labelled words, respectively. To see regularity, an automaton
can guess the letter at each block and check the corresponding game
or its complement for every bit. It also checks the fixed padding
and runs the finite word test up to a required stop. A universal safety
test suffices for a fixed constant tree. The principal downsets
distinguish the letters. Only the unrestricted presentations of the
data need to verify false bits.

\begin{proof}[Proof of Theorem~\ref{thm:partition}]
Given a regular invariant, we implement each of the two upward
languages by guessing a tagged lower word with the finite word
automaton for the desired class. At a block we require, by positive
conjuncts, all the game bits in the downset of the guessed letter.
For a legal letter $s$ this says precisely that the guess is below $s$.
An odd search priority forces an accepting stop, with least-priority
navigation within blocks. Plays entering game tests never return.
The resulting $J$-tests satisfy \eqref{eq:partition}. Their behaviour
off $D$ is immaterial.

Conversely, we apply Lemma~\ref{lem:pair} to \emph{all} states of both
proposed tests, restricting their input at a marker root by fixing
unused coordinates. The same two games $l,h$ now represent false
and true bits, respectively, throughout every word. Increasing a
letter enlarges its downset. By the block construction the state
answers therefore increase by inclusion for every fixed valuation at
the continuation. Backward induction from the stop gives upward
closure of each induced word test.

The uniform choice of markers also gives regularity. Each letter
acts by a fixed map on the two winning state vectors at the continuation.
Starting with the constant stop vector, a finite automaton can thus
compute the answers by reading backwards. Reversal gives regular word
tests in the ordinary order. They partition the legal words and respect
the labels, so restriction to tag zero gives \eqref{eq:invariant} and
$M$ must halt.

The map from blank-input halting is computable and preserves both
answers. Every recursively enumerable set reduces to this halting
problem by hardwiring an input into its recognizer and looping on
rejection. Enumerating pairs and checking \eqref{eq:partition} gives
recursive enumerability.

Finally, the upward closure of either labelled set alone always yields
a one-sided $J$-separator by the same construction. Distinct lower words
are incomparable, so this closure avoids the other labelled set. The
fixed block structure gives the shape assertion.
\end{proof}

A partition on \emph{all} trees would impose extra constraints. At a
given length one could set every bit in every block to true, obtaining
a common upper bound for all legal words under the two chosen markers.
Upward closure and disjointness there would force one class at that
length. Mixed tags and arbitrary bit vectors were deliberately excluded
from $D$. Prescribing a class for every unlabelled example in advance
can also exclude the partition supplied by the invariant.

\section{From one separator to a partition}\label{sec:separation}

Using a single separator together with its complement need not yield a
partition in $J$, because complementation may shift priorities to
$J+1$. We ask more of the separator instead, requiring it to give the
right answer in every context with a forced value; its states will
then yield both classes of the partition.

\begin{theorem}[Alternating separation]\label{thm:separation}
For each fixed interval $J$ with $|J|\ge3$, the following problem is
recursively enumerable complete. Given disjoint regular tree
languages $P,N$, does one $J$-test accept every member of $P$ and
reject every member of $N$?
\end{theorem}

We transform any instance of Theorem~\ref{thm:partition} for this $J$
into a pair $P,N$ by closing the examples in $D$ under well-founded
substitution of terms encoding strategies.

\subsection{Two operations on marked games}

A $J$-test cannot decide who wins a game of index $I=J+1$, but a
single branch can witness the failure of a proposed strategy. We use
this observation for both players, recording the outcome from Eve's
point of view.

A marking $x:\Dir^*\to\Dir$ specifies a direction at every node of
an $I$-game $g$. We associate two bits with it,
\begin{align*}
 E(g,x)=1\quad &\iff\quad
 \text{every play obeying }x\text{ at Eve nodes has even recurring maximum},\\
 A(g,x)=1\quad &\iff\quad
 \text{some play obeying }x\text{ at Adam nodes has even recurring maximum}.
\end{align*}
Each node of a game tree has a unique direction history. Thus markings
can specify complete strategies, with arbitrary choices at unused nodes.
By determinacy,
\begin{equation}\label{eq:mark}
 g\in W(I)\quad\iff\quad \exists x\ E(g,x)=1
              \quad\iff\quad \forall x\ A(g,x)=1.
\end{equation}

When the marking is visible, each operation and its complement has a
$J$-test. For $A=1$ the automaton guesses a branch following Adam's
marked directions and checks even maximum recurrence by the \Buchi{}
ceiling and cutoff test. For $E=0$ it follows Eve's marked directions
and tests odd maximum recurrence. At an unrestricted node either direction may be
guessed. Dualizing gives the two other tests with a co-\Buchi{} pair.
Both pairs fit in $J$.

\subsection{Terms and their possible values}

Other examples can now supply the marking bits. Even when some bits
are left open, every allowed marking may give the same outcome.
These forced outcomes will constrain the separator.

A valid term $t$ has a nonempty set $\Val(t)\subseteq\Dir$ of
possible values, given by the following rules.
\begin{enumerate}
\item A leaf contains $z\in D$. Its set is $\{1\}$ on $S$, $\{0\}$
on $T$ and $\Dir$ elsewhere in $D$.
\item Negation has one immediate argument $s$ and set
$\{1-i:i\in\Val(s)\}$.
\item A term with operation $O\in\{E,A\}$ consists of an $I$-game $g$
and an independent argument $t_u$ at every node $u$ of $g$. Its set is
\[
 \{O(g,x): x(u)\in\Val(t_u)\text{ for every }u\}.
\]
\end{enumerate}
An edge to an immediate argument is a \emph{call}. We forbid infinite
chains of calls. This leaves the games themselves infinite and allows
the ranks of the arguments of a single game to be unbounded. Repeated
copies are independent occurrences. Recursion on the countable set of
occurrences is well founded. Indeed, we may assign ranks by
$\rho(t)=\sup\{\rho(s)+1:s\text{ an immediate argument of }t\}$,
with empty supremum zero. If any occurrences remained unranked after
stabilization, one could repeatedly choose an unranked child,
contrary to the call condition. Induction gives nonempty sets, since
one may select the smaller available value at every argument.
The \emph{positive} and \emph{negative} terms form the sets
\[
      P=\{t:\Val(t)=\{1\}\},\qquad N=\{t:\Val(t)=\{0\}\},
\]
where both sets include only valid terms. A valid term with both values
is neutral.

For a concrete encoding we use a header tag for the constructor and,
for example, the child at $0$ for its leaf object, its negated argument
or the root of its game skeleton. At a skeleton block the root carries
the game letter and addresses $00,01,10$ start the two successor blocks
and the attached term. The remaining parts may be ignored. A single
finite product alphabet suffices. At a leaf we project to the alphabet
of $D$, whereas inserting a term retains every coordinate of its subtree.
Every argument has a single entry and a play entering it never returns.

\subsection{Effective recognition of the forced values}

Here we are constructing the regular input languages $P,N$, so we
may still use unrestricted priorities. For validity we parse all reached
constructors, check $D$ on each leaf and check the call condition
universally as in Section~\ref{sec:blocks}. In particular, a play may
stay in a skeleton forever without making any more calls.

First suppose a skeleton displays a nonempty allowed set $Y_u$ at each
node. To restrict a player means to allow just the directions in $Y_u$
at that player's nodes. The following table gives exact tests for
possibility.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Operation & Value $1$ possible & Value $0$ possible\\
\midrule
$E$ & Eve wins with Eve restricted & Odd branch respecting Eve's sets\\
$A$ & Even branch respecting Adam's sets & Adam wins with Adam restricted\\
\bottomrule
\end{tabular}
\end{center}
A branch uses choices at distinct nodes, so its constrained directions
extend to a full allowed marking. The same extension works for a
strategy on the game tree. Conversely, a witnessing marking supplies
the indicated strategy or branch. All entries are ordinary regular
game or branch tests. An exact value set is specified by taking each
entry or its complement according to the requested membership.

We make these Boolean combinations \emph{before} introducing recursive
calls. Thus, when a transition consults a displayed letter, we can
disjoin over the three possible nonempty sets $Y$, conjoining the
transition for each guess with a call requesting exactly $Y$ at the
attached term. No recursive call is complemented. At a leaf the tests
are Boolean combinations of $D,S,T$, and negation exchanges the requested
bits. By induction on the call relation exactly one guess can be
verified at each use, even if different states read the same node.

A separate validity test checks all argument subtrees not visited by
the guessed witness, leaving unused padding coordinates unconstrained.
The resulting alternating system is finite, with unrestricted
priorities. On a valid
input each infinite play eventually stays in one component. We have
therefore recognized the exact sets, and in particular constructed
disjoint regular $P,N$, without projecting arbitrary alternating runs.

\subsection{Building a separator from a partition}\label{sec:actual}

A partition as in \eqref{eq:partition} settles every neutral leaf.
Here $C_0$ contains the positive examples, so $C_0$ tests for $1$
and $C_1$ for $0$. Applying negation and the two game operations to
the actual argument bits recursively selects one allowed bit per valid term.

We implement the two tests for actual bits by mutual recursion.
Negation interchanges them. At a game we run the fixed-marking test
for the desired outcome, true or false. Whenever it needs a marking
bit, we guess the bit and conjoin the transition for that guess with
the corresponding test on the attached term. Navigation carries the
least priority. On valid terms the verifying guess is unique by
well-founded induction, and every play makes only finitely many calls.
This gives two $J$-tests. The test for $1$ separates $P$ from $N$.
It may change its answer on a neutral leaf when the partition changes,
and the change may affect arbitrarily many enclosing operations.

\subsection{A shortest path of state answers}\label{sec:path}

Let $B$ be a $J$-separator. Its initial state distinguishes the two
signs. Its other states tell us how a term behaves as an argument.
Together they separate the signs even in the undirected graph in
which we join comparable sets of states.

For each valid term let $v(t)=\Win_B(t)$, and write
\[
 \mathcal R=\{v(t):t\text{ valid}\},\quad
 \mathcal R_+=\{v(t):t\in P\},\quad
 \mathcal R_-=\{v(t):t\in N\}.
\]
The initial state belongs to every vector of $\mathcal R_+$ and to
none of $\mathcal R_-$. A neutral term need not have a vector distinct
from all signed vectors. We order $\mathcal R$ by inclusion.
Disjoint substitution shows that increasing any of the attached
vectors can only increase the root vector. This holds even under
negation, since we compare \emph{state answers}.

For an upward set $K\subseteq\mathcal R$, the test
\begin{equation}\label{eq:upset}
                  \Phi_K=\bigvee_{v\in K}\ \bigwedge_{q\in v} B_q
\end{equation}
uses the states $q$ of $B$ as initial tests. On a realized vector $w$
it asks whether some $v\in K$ satisfies $v\subseteq w$, equivalently
$w\in K$. Nothing is required at unrealized vectors.

Suppose first that a positive and a negative vector have a common
upper bound in $\mathcal R$. On a winning game we can supply a
witnessing marking for $E$ by using positive and negative representatives
of its bits. Replacing them all by one fixed term realizing the upper
bound preserves acceptance. On a losing game even this constant
argument cannot make $E$ true, so the resulting term is forced negative.
Thus on constant-argument terms the separator would decide $W(I)$.

For a longer path we can still bring the two representatives to a
common term, but some steps may now decrease the root vector. We
shall follow the same sequence of comparisons from both ends and
change the upward test at the root to allow for these steps.

\begin{fact}
The undirected comparability graph of $\mathcal R$ has no path from
$\mathcal R_+$ to $\mathcal R_-$.
\end{fact}

\begin{proof}
Suppose there is a shortest such path
\[
             p_0,p_1,\ldots,p_d,\qquad
        p_0\in\mathcal R_+,\quad p_d\in\mathcal R_- .
\]
The inclusion $p_0\subseteq p_d$ contradicts the initial state. If
$p_d\subseteq p_0$, insert a negative and a positive representative,
respectively, below the same negation header with fixed padding.
Their signs are exchanged and inclusion is preserved, again a
contradiction. Thus $d\ge2$. The strict comparisons on the path
alternate in direction, since two in the same direction would give
a shortcut by transitivity.

Let $u=p_1$ and $k=d-1$. Reading the $k$ comparisons from $p_d$ back
to $p_1$ gives a pattern of directions, with equality allowed at each
step. The same pattern takes $p_0$ to $u$ in $k$ steps. Indeed, after
$k-1$ equalities at $p_0$ the step to $p_1$ has the required final
direction by alternation. For instance, on the path
\[
       p_0\supseteq p_1\subseteq p_2\supseteq p_3\subseteq p_4
\]
the walks $(p_4,p_3,p_2,p_1)$ and $(p_0,p_0,p_0,p_1)$ both have
pattern down, up, down. We fix one representative for each vector
of the path, with the required signs at the ends, and write $s$ for
the representative of $u$.

\smallskip
\noindent\emph{Last comparison upward.}
Let $H$ be the vectors reachable from $\mathcal R_+$ in $\mathcal R$
by the $k$ non-strict comparisons of this pattern. Increasing the last
vector preserves the last comparison, so $H$ is upward. It misses
$\mathcal R_-$ by minimality of $d$, since equalities can be removed.
We apply $E$ to the game $g$ with argument $s$ at every node.

If $g\notin W(I)$ no marking works, so the term is negative.
If $g\in W(I)$, a witnessing marking in \eqref{eq:mark} tells us
where to begin the walks. We place the representative of $p_0$ at
every $1$ and that of $p_d$ at every $0$. This gives a positive
term, since every bit is forced. We move both families of arguments
along their walks simultaneously. Each intermediate term is valid,
since a chain starting in the new game can enter only one attached
term, itself valid. Disjoint substitution compares the root vectors
in the prescribed direction at each step. Hence the final vector
belongs to $H$.

\smallskip
\noindent\emph{Last comparison downward.}
This time let $H$ consist of the vectors reachable from $\mathcal R_-$
by the same pattern. It is downward and misses $\mathcal R_+$. We
apply $A$ with constant argument $s$. If $g\in W(I)$ every marking
makes $A$ true, so this term is positive. If $g\notin W(I)$, a marking
of Adam's winning strategy makes $A$ false. With the same signed
representatives for its bits we begin at a negative term, and the
$k$ simultaneous steps place the final vector in $H$. The upward set
we need is now $\mathcal R\setminus H$.

In either case \eqref{eq:upset} for the indicated upward set tests
$W(I)$ on the constant-argument terms. To obtain a $J$-test on games
alone, we fix the truth of each state at $s$ and at each spare subtree.
We can then collapse the bounded skeleton blocks by \eqref{eq:collapse},
folding the header and the initial combination into the first transition.
Infinite sequences of blocks preserve the recurring maximum, and
entering a fixed argument ends the simulation with its actual result.
Only existence of the finite truth vectors is needed, and we have
contradicted Lemma~\ref{lem:strict}.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:separation}]
The union of the components meeting $\mathcal R_+$ and the union of
all remaining components are both upward within $\mathcal R$. The
second contains $\mathcal R_-$. Their formulas \eqref{eq:upset}
therefore partition the valid terms. We apply the formulas at a fixed
leaf header with the argument variable and all unused coordinates
fixed. Evaluating the header down to the variable entry leaves positive
combinations of state tests there. These are $J$-tests
partitioning $D$ with $S,T$ on the required sides. Together with
Section~\ref{sec:actual} this proves the reduction. Enumerating
separators and checking the two regular conditions proves recursive
enumerability.
\end{proof}

\section{A cover with prescribed union}\label{sec:cover}

We now need to recognize the domain itself in $J$. Checking an exact
word encoding requires testing losses as well as wins, which may take
us outside $J$. Asking only for enough wins to witness a legal lower
word avoids these negative queries. Several lower words may then be
witnessed at one leaf. We allow both answers there while retaining
the prescribed answers on the original signed terms.

\begin{theorem}[Prescribed union]\label{thm:cover}
For every fixed interval $J$ with $|J|\ge3$, given a $J$-test for $U$
and presentations of disjoint regular $V_0,V_1\subseteq U$, existence
of a cover \eqref{eq:cover} is recursively enumerable complete.
Equivalently one can require $J$-languages $M_0,M_1$ with
\[
       M_0\cup M_1=U,\qquad M_0\cap V_0=M_1\cap V_1=\varnothing .
\]
\end{theorem}

\begin{proof}
The conventions correspond by $X_i=M_{1-i}$. Coverage of $U$ suffices
in the second formulation, since we can intersect each test with $U$.

We return to the word encodings of Section~\ref{sec:wordtrees}, keeping
the original $P,N$. An enlarged leaf need only have a finite sequence
of blocks ending at a stop and witness a tagged lower word for some
vertex of $W'$. To witness the word, all bits in the principal downset
of each of its letters must be true in the corresponding block. Extra
bits and unused padding are immaterial. The odd finite search and
positive game queries of Section~\ref{sec:wordtrees} give a $J$-test.
Every original legal word passes, since every upper word has a lower
endpoint, but the word witnessed need no longer be unique.

Let $U$ consist of the terms with these enlarged leaves and no infinite
chain of calls. A universal check of all arguments assigns a lower even
priority to skeletons and a higher odd priority to calls. On entering
a leaf the check passes permanently to the enlarged leaf test. Parsing
is independent of the game bits, so this gives the promised $J$-test for
$U$. We index the prescribed sets by their forced \emph{bits}, setting
\[
                         V_0=N,\qquad V_1=P
\]
(whereas $C_0$ held the positive examples in
Theorem~\ref{thm:partition}). The sets are disjoint and included in $U$.
In any cover, $X_1=M_0$ is a $J$-separator of $P$ from $N$. The
extraction in Theorem~\ref{thm:separation} and the invariant argument
then imply that $M$ halts.

If $M$ halts, at least one of the two upward word tests from the
invariant succeeds at every enlarged leaf. Indeed, the leaf witnesses
some tagged lower vertex and this vertex belongs to one of the classes.
Both tests may succeed when the leaf dominates lower words in different
classes.

We intersect each of the two recursive tests of Section~\ref{sec:actual}
with $U$. To see by well-founded induction that they cover $U$, consider
a game operation. At all its immediate arguments we may simultaneously
choose a successful bit, taking the smaller in a tie. Under this marking
one of the two fixed-marking tests succeeds, and all calls checking
the chosen bits can be won. Negation just exchanges the tests. On the
original valid terms the two tests still return the unique bit computed
from the partition. Calling the tests for $0,1$ respectively $X_0,X_1$ gives
exactly \eqref{eq:cover}. Enumeration proves the upper bound.
\end{proof}

\subsection{Why independent arguments do not suffice}\label{sec:independent}

For a cover in the $M_i$ convention, the relation
$M_0(x)\lor M_1(y)$ contains the diagonal of $U$ and misses
$V_0\times V_1$. With $x,y$ in the two children of a fixed new root,
it has a $J$-test. One might try to prescribe such a relation directly.
The following restriction explains why we will instead synchronize
letters at corresponding addresses.

\begin{proposition}[Sections at independent arguments]\label{prop:sections}
For the instances just constructed, let a regular relation $B(x,y)$
on two independent subtrees contain the diagonal of $U$ and miss
$V_0\times V_1$. If $B$ has a $J$-test, the specific language
\[
                   K_B=\{x:\exists y\in V_1\ B(x,y)\}
\]
is a $J$-separator of $P$ from $N$. The given presentations of $B$ and the instance yield an effective
unrestricted presentation of $K_B$. If any such presentation of $K_B$
has $m$ states, then $M$ halts in fewer than
$\binom{m}{\lfloor m/2\rfloor}$ steps. No total effective choice of regular relations on
all machines can meet these conditions, including $J$-recognizability,
on every halting instance.
\end{proposition}

\begin{proof}
The diagonal gives $P=V_1\subseteq K_B$ and the excluded product
gives $K_B\cap V_0=\varnothing$. In the other orientation the projection
$\{y:\exists x\in V_0\ B(x,y)\}$ contains $V_0$ and misses $V_1$.

Independence of the two subtrees makes the first projection effective.
For any fixed automaton for $B$, regular emptiness lets us enumerate
the state vectors realized by $y\in V_1$, using both truth values of
each state in these emptiness tests. For each vector we can evaluate
the root with those right answers. The disjunction of the resulting
sections is a positive combination of state tests on $x$ with an
effective size bound. Applying the same argument to an existing
$J$-presentation shows that $K_B$ has index in $J$, even if only the
unrestricted presentation was supplied.

We give the size argument needed for the last claim. Suppose that
a \emph{fixed language} $K$ separating $P,N$ has an unrestricted
presentation $B_0$ with $m$ states and also some $J$-presentation
$B_1$ of unknown size. For every $h$ such that $M$ executes $h$ steps, we claim
\begin{equation}\label{eq:antichain}
                h+1\ \le\ \binom{m}{\lfloor m/2\rfloor}.
\end{equation}
The point is that even an unrestricted presentation of this particular
separator bounds the computation, without a size bound on $B_1$.

To compare the two automata we use a preorder defined by the language
itself. A context has an arbitrary nonempty family of pairwise
incomparable holes, possibly infinite, all filled with the same tree.
For valid terms we write
\[
 s\preceq t\quad\iff\quad
   \text{for every such context }C,\quad C[s]\in K\ \Longrightarrow\
   C[t]\in K .
\]
We include the identity context and allow arbitrary surrounding trees.
For either automaton, inclusion of winning state
sets implies $\preceq$ by disjoint substitution. Hence the quotient
by mutual comparison is a partially ordered set of at most $2^m$
classes, since equal $B_0$ vectors give equal classes. Membership in
$K$ is constant on a class by the identity context.

Two properties let us repeat the no-path proof of Section~\ref{sec:path}
on these classes. First, replacing one fixed argument by a larger one
at any selected disjoint occurrences can only increase the class of the
result, provided both terms are valid. Indeed, inside any outer context
we can make holes of all selected occurrences in all its copies. The
defining implication gives the required comparison, and an empty selection
changes nothing. For each step of the two walks we can first replace
the arguments at the $1$ positions, then those at the $0$ positions.
Both comparisons go in the same direction, so transitivity suffices.
This works under a negation header as well.

Second, every upward set of classes pulls back to an upward set of
realized $B_1$ vectors, so \eqref{eq:upset} implements it by a
$J$-test. The two automata thus divide the work: $B_0$ bounds the
number of quotient classes, while $B_1$ supplies the $J$-tests for
upward unions of classes. Identity and negation exclude a single comparison between
opposite signs. A shortest path of length at least two now gives the
two walks of Section~\ref{sec:path}: if the last comparison is
upward, we use the upward set of classes reached from the positive
side with $E$; otherwise we take the complement of the downward set
reached from the negative side with $A$. Either case yields an
impossible $J$-test for $W(I)$.

Thus $B_1$ supplies positive tests for the two unions of components
used to extract the partition, but on valid terms the $B_0$ vector
alone determines their answers. We choose the marker pair for these
extracted $J$-tests as in Theorem~\ref{thm:partition}. With those markers
we encode, at tag zero, the ordinary configuration reached after $h$
steps on a sufficiently long tape with both capacities greater than
$h$. It belongs to the invariant class of the start.

There are $h+1$ block boundaries along the first run of $h$ ones,
including both ends. At each cut we record the set of winning states
of $B_0$ on the continuation. If two sets were comparable, we could
delete the intervening blocks. By disjoint substitution the unchanged
prefix, including the leaf header, transports that comparison to the
two whole terms. Both are valid, since a spare zero keeps the shortened
field nonempty. Their classes are comparable and hence in the same
component. The shorter word would therefore have the
invariant answer despite having a checking path to $T_0$ because
of its unequal counts, a contradiction.

The recorded sets form an antichain. In a uniformly random ordering
of the $m$ states, a given set of size $r$ occurs as an initial
segment with probability $1/\binom mr$. These events are disjoint
for incomparable sets. Summing proves \eqref{eq:antichain}, including
the case $h=0$.

A total procedure prescribing $B$ would therefore compute an
unrestricted automaton for $K_B$ and a time bound valid whenever $M$
halts. Even on a nonhalting input the construction of the section
terminates. Running $M$ up to the bound would decide halting.
\end{proof}

We therefore compare letters at corresponding addresses of a common
tree in Section~\ref{sec:decoder}.

\pagebreak[3]
\section{The prediction game}\label{sec:prediction}

If Eve knew Adam's moves, she could fix her own strategy and choose
a run of a word automaton on the resulting path. A cover offers only
a prediction, so whenever Adam departs from it Eve starts a new run
on the new predicted path. To prevent repeated departures from hiding
an infinite losing play, we impose a global path condition before
analysing how the forecasts are used.

\subsection{Four letters and a path condition}

In a game $g$ of index $I=J+1$ we leave Eve both moves. At Adam's
nodes we distinguish free moves, where a prediction can fail, from
forced moves. An immediate loss for Eve will let us mark positions
outside her strategy. The table gives the rules of the \emph{modified game}.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
Letter & Rule\\
\midrule
$\free$ & Adam chooses either direction.\\
$\stopper$ & Play ends with an Eve loss.\\
$\force_0$ & Play must take direction $0$.\\
$\force_1$ & Play must take direction $1$.\\
\bottomrule
\end{tabular}
\end{center}
Infinite plays retain the underlying priorities. To see the danger
of unrestricted restarts, consider $I=[1,3]$ and unfold an Adam vertex
of priority $3$ labelled $\free$, with left successor an even sink
and right successor itself. Adam wins by always returning. If Eve
predicts left each time, a test rewarding every departure from her
prediction would reward every return.

To rule out such a branch we impose the following \emph{path condition}.
\begin{equation}\label{eq:path}
 \begin{gathered}
 \text{Every branch of odd maximum recurrence contains}\\
 \text{only finitely many occurrences of }\free .
 \end{gathered}
\end{equation}
A branch here is \emph{any} infinite path of the underlying tree.
It may ignore forced moves and pass through $\stopper$. The language
$F$ requires both \eqref{eq:path} and an Eve win in the modified game.
The rightmost branch above violates \eqref{eq:path} whatever Eve predicts.

The modified game itself gives an alternating test. To detect a
violation of \eqref{eq:path}, a \Buchi{} monitor guesses a branch,
an odd ceiling and a cutoff after which larger priorities are forbidden.
It waits alternately for the ceiling and for $\free$, marking each
completed pair. Infinitely many marks are equivalent to both events
occurring infinitely often. Dualizing gives the path test and hence
regularity of $F$.

\subsection{The four transition implications}

Restricting Adam's choice or replacing an immediate loss by a
continuation can only help Eve, so the language $F$ is increasing in
the natural order on the four decorations. Requiring the transitions
of a $J$-recognizer themselves to respect these comparisons is much
stronger, and in fact impossible.

We order each lower letter $\free,\stopper$ below each upper letter
$\force_0,\force_1$. For a fixed state, owner Adam and underlying
priority, let $\delta_b$ be the transition on decoration $b$.
A \emph{positive presentation in this order} requires that on every
Boolean assignment to the coloured successor atoms $(e,q,k)$ (where
$k$ is the move priority), including assignments unrealizable by trees,
\begin{equation}\label{eq:positive}
 \delta_b\ \Longrightarrow\ \delta_c
 \qquad(b\in\{\free,\stopper\},\ c\in\{\force_0,\force_1\}).
\end{equation}
Block contraction in Section~\ref{sec:total} will give precisely this
strengthening of language monotonicity.

\begin{lemma}\label{lem:positive}
The language $F$ is increasing in the letter order and has no
positive $J$-presentation in that order.
\end{lemma}

\begin{proof}
An increase can only remove occurrences of $\free$, preserving the
path condition. It also preserves a winning strategy for Eve, since
it restricts Adam's choice or replaces an immediate loss which that
strategy never reaches.

To exclude positive presentations we shall erase the decorations
and recover $W(I)$. Suppose first that Eve wins $g$. We mark every
Adam node reachable under her winning strategy by $\free$ and every
other Adam node by $\stopper$. The strategy still wins. A path
following it has even outcome. After the first disobedient move a
path has left the strategy subtree forever, so it sees only finitely
many $\free$ nodes. This lower labelling $b$ gives $(g,b)\in F$.
For an unfolding of a finite graph, leaving the strategy subtree is
a property of the history. Returning to the same graph vertex need
not return to that subtree. Using $\free$ everywhere could violate
the path condition.

If Adam wins $g$, his winning strategy gives an upper labelling $c$.
We complete the strategy arbitrarily away from its reachable part
and mark each Adam node by $\force_i$ for the prescribed direction
$i$. Then $(g,c)\notin F$, since Eve loses the modified game.

Suppose a positive $J$-presentation $B$ exists. On ordinary games
let $B'$ replace every Adam transition by
$\delta_{\free}\lor\delta_{\stopper}$. For every lower labelling $b$
and every upper labelling $c$ we have
\begin{equation}\label{eq:sandwich}
 B\text{ accepts }(g,b)\quad\Longrightarrow\quad
 B'\text{ accepts }g\quad\Longrightarrow\quad B\text{ accepts }(g,c).
\end{equation}
For the first implication Eve can always choose the disjunct used by
$b$. For the second, consider the transitions in disjunctive normal
form. Each clause chosen in $B'$ at an Adam node contains a clause
for the upper letter there. Indeed, on the assignment making precisely
the coloured atoms of the chosen clause true, \eqref{eq:positive}
makes the upper transition true as well. It therefore has a clause
contained in the assignment. Eve can play that clause and simulate
the strategy of $B'$ after each reply. Adam's reply has exactly the
same state, direction and colour in the simulation. An empty contained
clause succeeds immediately.

With the lower labelling on an Eve win and the upper one on an
Adam win, \eqref{eq:sandwich} shows that $B'$ recognizes $W(I)$,
contrary to Lemma~\ref{lem:strict}.
\end{proof}

The converse of the first implication in \eqref{eq:sandwich} with an
existential choice of $b$ would be unjustified. Two obligations may enter
one child, one requiring $\free$ or either upper letter and the
other requiring $\stopper$ or either upper letter. They can take
different lower disjuncts at that child in $B'$, although no single
lower letter satisfies both. The two implications avoid any such
consistency assumption.

\subsection{Positive use of forecasts}

To recognize $F$ in $J$ we supply a small set of local predicates at
each Adam node and query them only positively. At a free node either
direction can be offered as a prediction, or even both; at a forced
node the only available forecast must be the prescribed move.

\smallskip
\noindent\begin{minipage}{\linewidth}
The table gives the predicates at Adam nodes, with
$R=\{i:R_i\text{ holds}\}$ the set of available forecasts.
\begin{center}
\begin{tabular}{@{}ccccc l@{}}
\toprule
Letter & $D$ & $C$ & $H_0$ & $H_1$ & $R$\\
\midrule
$\free$    & 1 & 0 & 0 & 0 & Any nonempty subset of $\Dir$\\
$\stopper$ & 0 & 1 & 0 & 0 & $\varnothing$\\
$\force_0$ & 1 & 1 & 1 & 0 & $\{0\}$\\
$\force_1$ & 1 & 1 & 0 & 1 & $\{1\}$\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}
\medskip

Here $D$ is a local predicate on a game position. It says that play
can continue, while $C$ says that the move is not free.

\begin{lemma}[Forecasts]\label{lem:forecasts}
For $|J|\ge3$, one $J$-test for $F$ uses only positive queries of
$C,H_0,H_1,R_0,R_1$ and works for every assignment in the table,
independently at every occurrence of $\free$.
\end{lemma}

\begin{proof}
At Adam nodes $\neg C$ indicates $\free$, and at Eve nodes this
indicator is always false. The \Buchi{} monitor can skip an occurrence
of $\free$, but can count one only by verifying it. Its dual therefore
checks \eqref{eq:path} with a co-\Buchi{} pair using $C$ positively.
Here Adam proposes a violating path, an odd ceiling and a cutoff.
Whenever he claims a free occurrence at an Adam node, Eve may challenge
by testing $C$ or let the monitor proceed. A completed pair receives
the higher odd priority and all other steps the lower even
priority. An infinite violation can sustain every challenge
against Eve and complete infinitely many pairs. In the absence of a
violation Eve can challenge the first false claim, and an honest play
completes only finitely many pairs.

For the modified game we check the predicted path until the first
departure. The nondeterministic word test for even maximum recurrence
uses an odd $a$ and the next even $a+1$ in $J$. From a waiting state
it may wait or choose an even ceiling and start checking on the current
symbol. Once committed it has no move on a larger priority. Successful
equality checks emit $a+1$ and all other moves emit $a$. A missing
move loses for Eve. An infinite word admits an accepting run exactly
when its recurring maximum is even.

In word state $q$ at current priority $k$, let $N_i$ be the disjunction
over the permitted word transitions from $q$ on $k$, each continuing
in direction $i$ with its new state and emitted priority. The restart
$Z_i$ ignores the current word transition and goes in direction $i$
with the waiting state and priority $a+1$. The initial state is the
waiting state. At an Eve node the transition is $N_0\lor N_1$, and
at an Adam node it is
\begin{equation}\label{eq:forecast}
        \bigvee_{i=0,1}
       \bigl((H_i\land N_i)\lor(R_i\land N_i\land Z_{1-i})\bigr).
\end{equation}
Queries are separate checks whose plays never return. After replacing
them by their values, \eqref{eq:forecast} is false at $\stopper$ and
equivalent to $N_i$ at $\force_i$, by absorption. At $\free$ Eve
offers an available prediction $i$. Adam can take the normal continuation
or the other direction with a restart. The normal word move can be
chosen after Adam's decision.

Assume \eqref{eq:path} and an Eve win in the modified game. Her
winning strategy and one available forecast at each $\free$ determine
a unique predicted future path from the current history, initially
and after each restart. This path follows her strategy, all forced
moves and the predictions. It avoids $\stopper$ and has even recurring
maximum. Eve can therefore choose an accepting word run for that path
and follow it until the first departure, when she chooses a new run
for the new predicted path. These choices
are made on a fixed input tree with perfect information. There is
no need for a deterministic online choice of word runs on all paths.
Infinitely many restarts win by occurrences of $a+1$. With finitely
many restarts the final run accepts.

Conversely assume \eqref{eq:path} and an Adam win in the modified
game. Adam follows his winning strategy at $\free$, taking a restart
exactly when its direction differs from the prediction. At $\force_i$
he can select the normal continuation even if Eve took the option with
the extra conjunct. He can challenge any false query. Reaching
$\stopper$ or a failed word move loses for Eve. Otherwise the resulting
infinite path has odd recurring maximum. By \eqref{eq:path} it has
only finitely many $\free$ nodes, hence finitely many restarts. An
accepting normal tail would accept an odd-maximum word, which is
impossible. This argument permits both predictions to be offered and
Eve to choose anew after any history.

Finally we conjoin the path check, which rejects when \eqref{eq:path} fails.
The \Buchi{} and co-\Buchi{} pairs can overlap, so either orientation
of a three-priority interval suffices.
\end{proof}

At $\free$ no nonempty forecast set is included in both singleton
sets at the upper letters. Positivity in the displayed predicates
therefore does not supply the four transition implications of
Lemma~\ref{lem:positive}. This leaves room for a cover to supply $R$.

\section{Common certificates and a total decoder}\label{sec:decoder}

A cover must supply forecasts, while its absence must force all four
implications of \eqref{eq:positive} simultaneously. To obtain a
\emph{single} side tree for $\stopper$ below both forced sides, we
equip it with both strategy certificates and retain them unchanged
when adding the base for either direction.

Let $U,V_0,V_1$ be the data of Theorem~\ref{thm:cover} over a finite
alphabet $\Sigma$. We construct a function on ordinary side trees
with values
\[
            \bot,\quad \free,\quad \stopper,\quad
            \force_0,\quad \force_1,\quad \top .
\]
A decoder is regular if each inverse image of a value is regular.
Its definition will use the presentations of the data alone.

\begin{lemma}[Four simultaneous comparisons]\label{lem:decoder}
There is an effective regular decoder with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Being different from $\bot$ and being equal to $\top$ have
$J$-tests. If \eqref{eq:cover} holds, there are $J$-tests for all
predicates of Lemma~\ref{lem:forecasts} satisfying its table on
every nonexceptional side.
\item If \eqref{eq:cover} fails, then for every finite family of
$J$-tests on sides, there are four sides $s_b$ decoding to their
respective ordinary letters $b$ such that their sets $v(s_b)$ of
successful tests satisfy
\[
    v(s_b)\subseteq v(s_{\force_i})
            \qquad (b\in\{\free,\stopper\},\ i=0,1).
\]
\end{enumerate}
\end{lemma}

\subsection{Checking a supplied strategy}

The priorities of a presentation of $V_i$ may lie far outside $J$.
Once a strategy is supplied, a single losing trace suffices to refute
it, so a co-\Buchi{} check will do.

Let $A_i$ be any alternating presentation of $V_i$ with state priorities.
As in the input conversion, sinks give nonempty lists of nonempty
clauses. A letter of the certificate alphabet $\Delta_i$ consists of
a symbol of $\Sigma$ and one legal Eve clause for \emph{every} state
of $A_i$ at that symbol. We write
$\lambda_i:\Delta_i\to\Sigma$ for the projection. A trace in a full
certificate tree starts in the initial state, selects an atom of the
indicated clause and follows its direction and next state, repeatedly.
A certificate is correct if every trace has even maximum recurrence.
It then gives a winning strategy on its projection. Conversely, positional
determinacy gives each member of $V_i$ a correct certificate, with
arbitrary legal choices at unreachable states.

To check a supplied certificate, it suffices to search for a losing
trace: a nondeterministic \Buchi{} automaton can refute a certificate
by guessing a trace with odd recurring maximum (using the \Buchi{}
ceiling test). Its dual is
the promised alternating co-\Buchi{} test. Legality is built into
the alphabet, and the traced priority of $A_i$ is finite data for
the checker. The cost of \emph{selecting}
one consistent table at every node of an unmarked input is a different
question.

\subsection{Three synchronized tracks}

There is no automaton comparing arbitrary trees in separate children
for equality. We display the base letter and both certificate letters
at a common address, so that a disagreement is witnessed at a single
finite address of the decoded tracks.

At each address of a full binary tree the base track has one bit per
symbol of $\Sigma$, and certificate tracks $0,1$ have one bit per
letter of $\Delta_0,\Delta_1$, respectively. Each bit is supplied by
a separate game tree and is true exactly on $W(J)$. We choose $m\ge1$ with
\[
                   2^m\ge 2+|\Sigma|+|\Delta_0|+|\Delta_1|.
\]
In a complete binary block of depth $m$ two leaves start the next
address blocks and one leaf per bit starts its game. Only the game
coordinate of the ambient alphabet is read at bit trees. All remaining
data are ignored. The instance fixes every address, including the
depth and the assignment of leaves. All bit trees at all addresses
are disjoint.

There is no promise that the bits describe three trees. A
\emph{collision} occurs if anywhere two distinct bits are true on
the same track at the same address. A $J$-test for its predicate
$\Col$ guesses a finite address with odd search priority and verifies
both bits positively. In the absence of collisions a track is
\emph{full} if it has some true bit at every address, in which case
the letter there is unique. A universal traversal of even priority
checks coverage by a disjunction of bit queries at each node.

Given a $J$-test on a track alphabet, we can check coverage and
successful evaluation together. We conjoin the coverage check with
a simulation which guesses a letter at each use and verifies the
corresponding bit by a separate conjunct. On a collision-free side
every successful guess must be the unique true letter, so even
different states visiting the same address agree. Bounded navigation
at the least priority preserves the priorities of plays staying in
the simulation, and a play entering a game test never returns. When
$\Col$ holds the result of this simulation will be immaterial.

To distinguish base membership, certificate validity and base--certificate
disagreement positively, we use three kinds of $J$-tests on these tracks.
\begin{itemize}
\item $D$ checks that the base is full and belongs to $U$.
\item $C$ checks that \emph{both} certificate tracks are full and
correct.
\item $B_i$ searches for an address and two true bits giving a base
letter $a$ and a certificate letter $d$ on track $i$ with
$a\ne\lambda_i(d)$. The search has odd priority until the witnesses
are checked.
\end{itemize}
On a collision-free side satisfying $D\land C$, let $t$ be the base
and let $t_i$ be the projection of certificate $i$. Then
\[
         B_i\iff t\ne t_i,\qquad t_i\in V_i,\qquad t_0\ne t_1 .
\]
Thus $B_0\lor B_1$ holds, with a witness at a single address.

\subsection{The complete case distinction}

A missing track, a bad certificate or a collision must still yield a
definite value. So must a semantic conflict: a full base belonging to
$U$ may disagree with both correct certificate projections, yielding
$\top$ even when none of the three tracks is malformed. The order of the cases matters. A collision takes precedence over a
missing letter. Without collision, $D\land C$ forces $B_0\lor B_1$
by the disjointness $V_0\cap V_1=\varnothing$ above (ruling out
$B_0=B_1=0$), so once disagreement with both certificates is
excluded, disagreement with one identifies the other; ordering the
table as below also keeps both exceptional checks positive.

\noindent\begin{minipage}{\linewidth}
The first applicable row determines the value.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Condition & Value\\
\midrule
$\Col$ & $\top$\\
$\neg D\land\neg C$ & $\bot$\\
$D\land C\land B_0\land B_1$ & $\top$\\
$D\land C\land B_1$ & $\force_0$\\
$D\land C\land B_0$ & $\force_1$\\
$D\land\neg C$ & $\free$\\
$C\land\neg D$ & $\stopper$\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}
\medskip

The preceding disagreement property makes the table exhaustive.
A collision takes precedence even on an incomplete track. With no
collision a partial track or a full but incorrect certificate can
cause its test to fail while the other test succeeds. No completion
of a missing track is sought. Unrestricted Boolean operations give
regular inverse images of all six values. Moreover
\begin{align}
 \text{nonbottom}&=\Col\lor D\lor C,\label{eq:nonbottom}\\
 \text{top}&=\Col\lor(D\land C\land B_0\land B_1).\label{eq:top}
\end{align}
Both are positive $J$-tests.

Suppose \eqref{eq:cover} holds. On nonexceptional sides we retain
the predicates $D,C$ and set
\begin{equation}\label{eq:predicates}
 H_i=D\land C\land B_{1-i},\qquad
 R_i=D\land\bigl(\text{full base satisfying }X_i\bigr).
\end{equation}
At $\free$ the base belongs to $U$, so at least one forecast is
available. At $\stopper$ neither is. At $\force_i$ the base agrees
with $t_i$ because disagreement with both has already been excluded.
Consequently it belongs to $V_i$ and only forecast $i$ holds. Testing
disagreement with the \emph{other} certificate realizes $H_i$
positively. This proves part (i) of Lemma~\ref{lem:decoder}.

\subsection{Four sides for an arbitrary observation}

The two lower sides play different roles. In the absence of a cover,
the free side is built from a base satisfying both comparisons for the
fixed observation family, while the stopping side must serve
simultaneously as a lower bound for both forced comparisons.

\begin{proof}[Proof of Lemma~\ref{lem:decoder}\textup{(ii)}]
Assume there is no cover, and let $v$ record the answers of any
finite list of $J$-tests on sides. At marker roots we consider all
states of all these machines as tests, with unused coordinates fixed.
Lemma~\ref{lem:pair} gives one pair $l,h$ for this entire list of
states. We use $l$ for false and $h$ for true at every bit.
All spare labels and subtrees are fixed.

Let $b(t)$ be the side giving exactly the base tree $t$ and no true
certificate bits. The map $w(t)=v(b(t))$ is a vector of $J$-tests
on $\Sigma$-trees. Each input letter fixes the markers at its block.
Substituting their state answers lets us collapse the block down to
the two continuing entries, preserving route maxima. The markers may
depend on the observations and their truth vectors need not be computed.

If each vector on $U$ could exclude one prescribed class by positive
queries, we could assemble a cover. More precisely, there must exist
$u\in U$ and $t_i\in V_i$ such that
\begin{equation}\label{eq:triple}
            w(u)\subseteq w(t_0),\qquad w(u)\subseteq w(t_1).
\end{equation}
Otherwise each vector $s$ realized on $U$ admits an index $i(s)$
such that no vector of a tree in $V_{i(s)}$ contains $s$. Indeed,
two containing vectors would give the triple for the same $u$.
We include the language
\[
           U\ \cap\ \bigcap_{k\in s}\{t:k\in w(t)\}
\]
in $X_{1-i(s)}$, taking the union for each destination. These are
finite positive $J$-constructions, with the usual conventions for empty
unions and intersections. They cover $U$, stay inside $U$, and
exclude $V_i$ from $X_{1-i}$ for each $i$. This gives precisely
\eqref{eq:cover}, a contradiction. The argument also handles an
empty input language.

\noindent\begin{minipage}{\linewidth}
For these particular $t_0,t_1$ we choose correct certificates
$c_0,c_1$ projecting to them. The following table specifies the
four sides. A dash means that every bit of the track is false.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Decoded letter & Base & Track $0$ & Track $1$\\
\midrule
$\free$ & $u$ & --- & ---\\
$\stopper$ & --- & $c_0$ & $c_1$\\
$\force_0$ & $t_0$ & $c_0$ & $c_1$\\
$\force_1$ & $t_1$ & $c_0$ & $c_1$\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}
\medskip

The decoder gives exactly these four values without exceptions. Since
the same complete certificates occur in the last three rows, changing
$\stopper$ to either $\force_i$ only turns false bits into true ones.
The simultaneous state inclusion for $l,h$ and disjoint substitution
give both inclusions from $\stopper$. In going from $\free$ to
$\force_i$ the base bits need not increase. Here \eqref{eq:triple}
compares $b(u)$ with $b(t_i)$ before we add either certificate.
Adding both now gives the two remaining inclusions.
In particular there is a single lower side for $\stopper$ below
\emph{both} upper sides. Two different witnesses for $\stopper$ would
not justify \eqref{eq:positive}.
\end{proof}

\section{The total index reduction and completeness}\label{sec:total}

The language must be fixed before a cover is known. Attaching a
decoded side to each Adam position determines a regular language on
all trees from $M$ and $J$ alone: a cover will supply the forecasts
needed to recognize it, while the states of any proposed $J$-test
provide the observations required by Lemma~\ref{lem:decoder}.

\begin{theorem}[Total language]\label{thm:total}
For every fixed finite interval $J$ with $|J|\ge3$ there is an
effective map from a deterministic machine $M$ to a regular language
$L_M$ of full ordered binary trees over two letters, presented by
an NPTA, such that
\[
            M\text{ halts on blank input}
            \quad\iff\quad L_M\text{ has a }J\text{-test}.
\]
Thus the alternating index problem for $J$ is recursively enumerable
complete, in particular for $J=[0,2]$.
\end{theorem}

\subsection{An answer on every tree}

From $M$ we compute $U,V_0,V_1$ as in Theorem~\ref{thm:cover} and
their decoder as in Lemma~\ref{lem:decoder}. Before the two-letter
coding the ambient alphabet can be taken to be
\[
         (\{\Ev,\Ad\}\times I)\times(\{\Ev,\Ad\}\times J).
\]
Only the block depths and control reflect the intermediate alphabets.
The ordinary game starts at the root and reads the first coordinate.
At each position $00$ and $01$ start the next positions, $10$ starts the
side tree and $11$ is spare. We ignore Eve's sides, intermediate
labels and irrelevant coordinates. The blocks in each Adam side
follow Section~\ref{sec:decoder}, reading the second coordinate at
marker games. Every input thus has a full game skeleton with pairwise
disjoint Adam sides.

The following rules, in order, define $L$ over this product alphabet.
\begin{enumerate}
\item If any Adam side decodes to $\bot$, reject.
\item Otherwise, if any Adam side decodes to $\top$, accept.
\item Otherwise, require $F$ on the game with the four decoded letters.
\end{enumerate}
The quantifiers inspect the entire skeleton, including nodes
unreachable under a particular strategy. In particular a top side
cannot override a bottom at another position.

An unrestricted presentation computes
\begin{equation}\label{eq:total}
     \text{all Adam sides nonbottom}\ \land\
       \bigl(\text{some Adam side top}\ \lor\ \text{simulation of }F\bigr).
\end{equation}
An even universal traversal checks the first condition and an odd
finite search looks for a top side. The simulation of $F$ uses the
ordinary modified game and path tests. Whenever it needs a letter,
it guesses one of the four ordinary letters and verifies its inverse
image by a separate conjunct on the side. In the absence of exceptions
exactly one guess is correct at every use. With exceptional sides
\eqref{eq:total} makes the result of the simulation immaterial. All
navigation is fixed and finite, and a play entering a side never returns
to the skeleton. This constructs $L$ independently of any proposed cover.

\subsection{From a cover to a test}

Suppose a cover exists. We need it only for the simulation, since
\eqref{eq:nonbottom} and \eqref{eq:top} already let us carry out both
global traversals in $J$. In the forecast test of Lemma~\ref{lem:forecasts}
we substitute the $J$-tests of Lemma~\ref{lem:decoder} for the positive
queries of $C,H_i,R_i$. Each query descends by bounded navigation of
least priority to the appropriate side.
A play entering the side takes its tail payoff from that test.
Otherwise the priorities are precisely those of the forecast
construction. On ordinary sides the table is correct. By \eqref{eq:total}
the $J$-test thus recognizes $L$ even with missing, contradictory or
invalid certificates.

\subsection{From a test to a cover}

Suppose that $B$ is a $J$-test for $L$ but no cover exists. Taking
\emph{every state} of $B$ as an observation at a side gives, by
Lemma~\ref{lem:decoder}(ii), four fixed sides $s_b$ satisfying the
four inclusions. On any decorated $I$-game we insert $s_b$ at each
Adam node labelled $b$, fixing all unused data independently of the
decoration. No exceptional side occurs, so on these inputs $B$ must
recognize exactly $F$.

To read off its transitions, consider any state of $B$ at the start
of an ordinary position block. We expand its finite formula game to
the depth-two leaves. An entry at $10$ is worth the truth of the
entering state on the chosen side, and an entry at $11$ its truth on
the fixed spare tree. At $00,01$ we retain each continuing atom with
its next direction, state and maximum priority on the route. The next
block's entry priority counts on the next route. By
Section~\ref{sec:blocks} these transitions
simulate $B$ with priorities in $J$. Every infinite play crossing
infinitely many blocks preserves the recurring maximum. Every play
ending the simulation at a side or spare receives the correct result
regardless of the finite prefix.

Only the truth vector at $10$ depends on the decoration at an Adam
node. The collapsed formula is positive in that vector for every
assignment to the coloured continuing atoms. The same four sides work
for every state. Thus the two inclusions from $\free$ and the two
from $\stopper$ imply \eqref{eq:positive}, giving a positive
$J$-presentation of $F$ contrary to Lemma~\ref{lem:positive}.

The order of choices is important. We first compute the language.
Only after a particular $B$ is given do we choose marker games for
its states. These games determine the observations on bases. Failure
of a cover applies to every such finite family, giving the triple
\eqref{eq:triple} and then the four sides. The sides remain fixed
across all decorated games in the contradiction. The effective map
uses none of these choices.

\subsection{Computability}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:total}]
We have shown that $L$ has a $J$-test precisely when the instance
has a cover. By Theorem~\ref{thm:cover} this happens exactly when
$M$ halts on blank input. Let $L_M=\pi^{-1}(L)$ under the coding of
Section~\ref{sec:alphabet}, and convert the unrestricted presentation
to an NPTA. The interval question is preserved in both directions.
Every step of this construction terminates without a halting bound.

The construction maps blank-input halting to feasibility, so
Theorem~\ref{thm:partition} and the subsequent reductions give
many-one hardness in the claimed direction. Section~\ref{sec:enumerate} gives recursive
enumerability. This also proves the Main Theorem.
\end{proof}

In particular no computable function of the input size bounds the
number of states needed by a smallest successful $J$-test, even if
the bound is required only on positive instances. At a bounded
number of states there are finitely many priority assignments and
positive Boolean functions on the finite successor alphabet.
Enumerating them and testing equivalence would decide feasibility.

\subsection{Leaving the starting parity open}\label{sec:gap}

Excluding $J$ leaves the other orientation of width $n$. One block
of the decoder will exclude it even when the machine halts. For the
upper bound it matters whether all components share an interval.

\begin{corollary}[One priority of uncertainty]\label{cor:gap}
Let $J=[i,j]$ have width $n\ge3$ and put $I=J+1$.
The languages $L_M$ of Theorem~\ref{thm:total} have effective
alternating presentations in \emph{both} $[i,j+1]$ and $[i+1,j+2]$.
None has an $I$-test. The least number of priorities with either
starting parity allowed is $n$ if $M$ halts and $n+1$ otherwise.
Thus distinguishing three from four is undecidable even given
presentations in both $[0,3]$ and $[1,4]$.
\end{corollary}

\begin{proof}
Before the two-letter coding, the side predicates $D,C,B_i,\Col$,
the two global checks and the path condition on visible letters all
have tests in $J$. Their duals fit in $I$. The modified game uses
$I$ and reads ordinary letters by Boolean combinations of the side
predicates. A play entering such a query never returns. In particular
the priorities of the machines for $V_i$ are only data for a trace
check using a co-\Buchi{} pair.

With disjoint copies of the controls, priorities on moves and
least-priority navigation within each part, the internal moves of
each strongly connected component therefore use priorities from $J$
or from $I$. This is the component condition
$\mathrm{Comp}(i,j)$ of~\cite[Definition~5.3]{FMS}, expressed in
our priority convention. To pass to state priorities we store the
incoming move priority. In a component containing a cycle each such
stored priority then comes from an internal edge, and an acyclic
singleton poses no restriction. In the binary coding we may repeat
the source priority while reading a block. This gives the first
interval. For the second, the usual component rescaling shifts the $J$
parts by two and leaves the $I$ parts unchanged. Every infinite play
eventually stays in one component, so this preserves its result.

The lower bound is already present in the collision rule. Suppose
the root is the only Adam node of the skeleton. In the first block
of its side we place a fixed winning marker and a variable game $g$
in two different base slots. There are at least two symbols in the
term alphabet. All other bits are false, including all bits in later
blocks. If $g\in W(J)$, the collision makes this side top. Otherwise
it is bottom, since the base is missing at the next block and both
certificate tracks are empty. Hence the answer is exactly $W(J)$
on the variable slot. Fixing everything else and evaluating the
finite prefix to that slot gives a test for $W(J)$ in any interval
containing both parities in which $L$ has a test.

But $W(J)$ has no $I$-test. On games with priorities in $I+1=J+2$
one could subtract two from the input priorities and run such a test,
contradicting Lemma~\ref{lem:strict} for target $I$. The coding in
Section~\ref{sec:alphabet} preserves all the intervals just used.

In the ordered list of priorities used by a presentation we may merge
successive entries of equal parity. Renumbering the resulting alternating
list consecutively, with the same initial parity, preserves the parity
of each recurring maximum. With at most $n$
entries the list fits in $J$ or $I$. With fewer than $n$ it always
fits in $I$, starting at $i+1$ or $i+2$. Since $I$ is excluded, a
presentation with at most $n$ priorities must have exactly $n$ and
yield a $J$-test. Theorem~\ref{thm:total} proves the claim.
\end{proof}

Define the \emph{local width} of a language as the minimum, over its
alternating presentations with state priorities, of the largest number
of distinct priorities in any one component. In this family it is
always $n$.
If every component of some presentation used at most $n-1$ priorities,
one could compress each component separately into $I$, starting at
$i+1$ or $i+2$. This contradicts the same lower bound. The undecidable
choice concerns a single interval common to all components.

For $i=0$ the $[0,n]$ bound here is on the supplied \emph{alternating}
presentation. Conversion to nondeterministic input preserves the
language and the question about the minimum, with no such claim for
the priorities of the converted input.

\subsection{Positive recognition in the same interval}\label{sec:positive}

We return to the distinction in Section~\ref{sec:prediction} between
monotonicity of a language and positivity of a transition. This time
we are given a test in the desired interval and ask only whether it
can be made positive. We order the letters $0<1$ and compare trees
pointwise. A test is \emph{positive in the
letter} if at every state its transition on $0$ implies its
transition on $1$ on all assignments to the successor atoms. We
use state priorities, or retain colours on the atoms for move
priorities. Equivalently, writing $p$ for the current bit, we may
use $p$ only positively. Indeed the transition can be written
$\delta_0\lor(p\land\delta_1)$. Such tests recognize increasing
languages by the clause simulation of Lemma~\ref{lem:positive}.

Without an index constraint an increasing regular tree language
always has a positive test. After conversion to a nondeterministic
automaton we can let it guess a smaller or equal letter at each node.
A run uses one guess per node, so acceptance gives a single smaller
or equal accepted tree. The conversion need not preserve the interval.

\begin{theorem}[Positive recognition]\label{thm:positive}
Fix $J=[i,j]$ of width $n\ge3$. Given an alternating $J$-test on
binary-labelled full binary trees recognizing an increasing language,
it is recursively enumerable complete to decide whether there is an
equivalent $J$-test positive in the letter. On the hard family the
ordinary minimum is $n$, and the positive minimum is $n$ or $n+1$,
allowing either starting parity. For intervals of width one or two
every increasing language given by a test in the interval admits
a positive test in that interval.
\end{theorem}

\begin{proof}
In Section~\ref{sec:total} we retain the ordinary game coordinate
and replace the second by a bit $p$. At each marker root $p$ gives
the answer previously supplied by the $J$-game. All other bits are
ignored. We call this language $H$. For now positivity concerns only
$p$, with the ordinary coordinate fixed.

\emph{An ordinary $J$-test without a cover.}
The predicates $\Col,D,C,B_i$ still have tests positive in $p$ in
$J$, since each query now reads a visible bit. What an ordinary test
gains is the ability to check $\neg C$ in $J$ on collision-free sides.
Either some certificate track has a missing letter at a finite address,
or a full track has a bad trace. In the first case we can guess the
address and test all its bits for zero. In the second we can guess a
bad trace by the \Buchi{} test of Section~\ref{sec:decoder}. A failed
trace guess on a partial track is harmless because the missing position
already suffices. We retain $H_i=D\land C\land B_{1-i}$ and set
\[
                  R_i=D\land(\neg C\lor B_{1-i}).
\]
This enables both forecasts at $\free$, only $i$ at $\force_i$
and none at $\stopper$. Thus Lemma~\ref{lem:forecasts} and the
two exceptional checks give an effective $J$-test for $H$ in all
instances. This is where direct access to a zero matters.

\emph{Positive tests.}
A cover allows us to use \eqref{eq:predicates} instead. All guesses
of track letters are verified by true bits, so this gives a positive
$J$-test. Conversely, in any such test for $H$ we may substitute the
$J$-game test for $p$ at a marker root and false elsewhere.
The finite block layout tells the control which case applies.
The game check starts at the current node by inlining its first
transition. It never returns, so even if another obligation continues
below that node the interval is preserved. The resulting test recognizes
$L$ before binary coding. By Theorem~\ref{thm:total} the machine halts.

Even without a cover we have a positive test using one more priority.
For the path condition we retain the positive check with $C$ from
Lemma~\ref{lem:forecasts}. In the modified game let $Y_e$ denote the
continuation in direction $e$ with the current game priority. At Adam
nodes forecasts are unnecessary if we use the transition
\[
      (D\land Y_0\land Y_1)\ \lor\ (H_0\land Y_0)\
                   \lor\ (H_1\land Y_1).
\]
At $\free$ this leaves both moves to Adam, at $\stopper$ it fails,
and at $\force_i$ it reduces to $Y_i$ by absorption. The game
uses $I=J+1$ and the checks use $J$. This positive presentation
in $[i,j+1]$ proves in particular that $H$ is increasing.

\emph{Counting priorities and removing the auxiliary alphabet.}
To force the ordinary lower bound we add a root selector in the ordinary
coordinate. It selects on the left subtree either $H$ or the ordinary
game $W(J)$, the latter ignoring $p$. Both use projections of a common
finite ordinary alphabet. This preserves the ordinary $J$ upper bound
and both positive upper bounds
when available. Fixing the selector and the unused data recovers
each section by a finite expansion, preserving positivity in $p$.
The game section excludes $I$ even for ordinary tests, as in
Corollary~\ref{cor:gap}.

We must encode the ordinary alphabet without imposing a spurious order
on its letters. In the left-chain layout of Section~\ref{sec:alphabet}
we reserve one bit position for each ordinary letter and one more for
$p$. Every block must have at least one ordinary position set. Subject
to this requirement the test accepts if some block has two such positions
set. Otherwise it simulates the selected language with the indicated
ordinary letters and bits. The first check is a universal traversal
and the second a finite search, both
positive. On the remaining inputs one may guess the ordinary letter
by testing its bit positively. Thus the ordinary and positive upper
bounds are preserved, and the larger positive bound gives monotonicity
on \emph{all} binary inputs.

In the reverse direction we give each ordinary letter its unique
single-bit code and fix the ignored subtrees. Expansion through a
finite block preserves positive dependence on its one variable bit
and keeps route maxima on the exits. Indeed, after a prefix of maximum
$a$ each subsequent exit colour $k$ becomes $\max(a,k)$. This
substitution preserves the transition implication
even when it identifies two atoms. Hence the expansion preserves
both kinds of lower bound. Priority compression as in
Corollary~\ref{cor:gap} preserves positivity and proves the two
minimum counts. Enumeration gives the upper bound on the decision
problem since the transition implications are finite truth-table tests.

Finally, in $[1,2]$ the nondeterministic \Buchi{} conversion of
Section~\ref{sec:small} allows us to guess smaller or equal letters
without leaving the interval. For $[0,1]$ we apply this to the
increasing language obtained by complementing both the input bits and
the answer, then undo both operations. Dualizing the transitions and
interchanging the letters preserves positivity. For an even singleton
the nondeterministic safety construction of Section~\ref{sec:small}
allows the same smaller-or-equal letter guess. The empty language uses
a false transition. Duality as above handles an odd singleton, and
even shifts cover all remaining intervals.
\end{proof}

\subsection{An arbitrary cost for positivity}\label{sec:cost}

The single extra priority appearing in Theorem~\ref{thm:positive} is a
feature of that construction rather than an upper bound: even with the
ordinary minimum fixed at three, the positive minimum can be
arbitrarily large. We therefore seek to raise the index of the games
used against a positive recognizer while keeping the ordinary test in
its original interval.

The difficulty is in the leaves. With the encoding of
Section~\ref{sec:wordtrees} even the ordinary recognizer would have
to query games of high index. We shall display the word bits themselves.
A positive test can then detect that a certificate omits a displayed
bit, but cannot in general detect the reverse discrepancy. We shall
see why the one direction suffices.

\begin{theorem}[Prescribed positive gap]\label{thm:cost}
Fix $J=[i,i+n-1]$ and $G=[i,i+m-1]$ with $3\le n<m$. From a machine
$M$ one can compute an ordinary $J$-test and a positive $G$-test
for the same increasing language of binary-labelled full binary trees.
Its ordinary minimum is $n$. Its positive minimum is $n$ if $M$ halts
and $m$ otherwise, allowing either starting parity. In the halting
case a positive $J$-test exists.
\end{theorem}

\begin{proof}
Let $K=G+1$. By the shift argument of Corollary~\ref{cor:gap},
$W(G)$ has no $K$-test. We use $G$ for both the marked games in
the terms and the outer prediction game. The
fixed-marking tests and the forecast construction still work in $J$.
Indeed their word monitors store the chosen ceiling from $G$ in
finite control and emit only a \Buchi{} or a co-\Buchi{} pair from $J$.
The impossibility argument of Lemma~\ref{lem:positive} applies to
positive presentations of the prediction game in $K$, since its
conclusion would be a $K$-test for $W(G)$.

\paragraph{Exposed word bits.}
We modify the word and term constructions of
Sections~\ref{sec:words}--\ref{sec:cover}. The term alphabet is now
$\Sigma_0\times 2^\Lambda$. The first coordinate contains all structural
data, including the letters of the marked games. At a word block the
subset of $\Lambda$ displayed at its root gives the true bits directly.
The marker games disappear, leaving a fixed continuation address.
Elsewhere the subset coordinate is ignored.
Write $t\le t'$ for equality of all structural data and pointwise
inclusion of the subsets. Positivity on this alphabet means transition
implication for each such letter comparison.

As before, original words require exact principal downsets and legality.
An enlarged word must reach a stop and support some tagged lower
vertex, meaning that the downset of each guessed letter is contained
in the displayed subset at that block. Write $U'$ for the enlarged
terms and $V'_0,V'_1$ for the original terms forced to $0,1$,
respectively. Finite search and the universal call check give a
positive $J$-test for $U'$. The exact-set construction gives regular
$V'_0,V'_1$. We claim the following for \eqref{eq:cover}.

\begin{enumerate}[label=\textup{(\roman*)}]
\item There is always a cover by upward sets, with no regularity
requirement. The invariant on ordinary vertices is equality of the
two counts, and in checking mode it is equality of the two
\emph{remaining} counts after the marked prefixes. Ordinary steps add one to
both counts, checking steps subtract one from both remainders,
and entry into checking mode preserves both. Thus \eqref{eq:invariant}
holds on every edge, including backward steps. We assign to an
enlarged word the bits of all supported lower vertices, using $1$ for
membership in this invariant. The set is nonempty and increases by
inclusion when bits are added. On an original word it is a singleton,
since both endpoints of an edge agree. We extend these sets by the
possible-value rules of Section~\ref{sec:separation}. Every old marking remains
available under an increase, and negating every member of a set
preserves inclusion of sets. On original terms the resulting set is
still a singleton contained in the original possible set. Taking
membership of each bit on $U'$ gives the claimed upward cover.
In particular
\begin{equation}\label{eq:nomeet}
 \text{there are no }u\in U',\ t_0\in V'_0,\ t_1\in V'_1
                 \text{ with }u\le t_0\text{ and }u\le t_1 .
\end{equation}
Indeed any bit covering $u$ would also cover the opposite signed term.

\item If $M$ halts there is a cover by positive $J$-tests. The
regular invariant gives the two recursive tests of
Theorem~\ref{thm:cover}, now with only positive subset queries in
each supported-letter check. As there, a single successful choice per
argument proves coverage, and uniqueness on original terms gives
the exclusions. We need no test computing all possible values on
enlarged terms.

\item A cover by positive $K$-tests implies that $M$ halts. Its
test for $1$ separates the two signed sets. In the shortest-path
argument of Section~\ref{sec:path} we may replace $W(I)$ by $W(G)$
and take $K$ as the test interval. The two walks would give a $K$-test
for $W(G)$, so the signed components are disjoint. Their upward
formulas and the fixed leaf header preserve positivity in the
displayed subsets. With fixed padding these partition tests give
regular upward word tests directly. Reading backwards from the stop
as in Section~\ref{sec:wordtrees}, we now use the increase of the
displayed downsets in place of the marker pair. Restriction to tag zero gives
a regular invariant.
\end{enumerate}

\paragraph{Comparing a base with a certificate.}
We return to the visible side bits of Section~\ref{sec:positive}.
At each address the base now has one slot per structural letter and one
independent slot per element of $\Lambda$. Only the structural
letters and the letters on the two certificate tracks are subject
to the collision and coverage checks. The independent slots display
an arbitrary subset, including the empty set. The certificates are
for $V'_i$ and specify both coordinates of their projections by a
single certificate letter.

With these conventions $D,C$ retain their definitions, with $U'$ in
place of $U$. The comparison $B_i$ now looks for a failure of inclusion.
It searches for a structural mismatch or an element displayed in the
base but absent from the projected subset of certificate $i$. To verify
the latter witness we test the base slot and a certificate letter
whose projection omits the element, both positively. With $D,C$ and
no collision, this says exactly $t\not\le t_i$. If both $B_0$ and
$B_1$ failed, the base $t$ would be a common lower bound in $U'$ of
two oppositely forced terms $t_0\in V'_0$ and $t_1\in V'_1$, contrary
to \eqref{eq:nomeet}. Thus \eqref{eq:nomeet} guarantees $B_0\lor B_1$,
making the ordered decoder table exhaustive. At $\force_i$ we now know
$t\le t_i$. For
any upward cover, membership of $t$ in the opposite class would
put $t_i$ in that class too. Hence \eqref{eq:predicates} still
gives exactly the required forecast when a positive cover is available.

We use \eqref{eq:total} with this decoder. All four kinds of tests
$\Col,D,C,B_i$ are positive in the visible bit and fit in $J$. For
$D$ we guess and verify the structural letter $a$. Writing $p_r$ for
the slot of $r\in\Lambda$, we simulate a transition by
\[
 \bigvee_{S\subseteq\Lambda}
   \left(\delta(q,(a,S))\land\bigwedge_{r\in S}p_r\right).
\]
Every verified guess underestimates the actual subset, whose
transition it implies by positivity, and the actual subset itself is
available. Consequently \eqref{eq:nonbottom} and \eqref{eq:top} give
positive exception checks. The three presentations differ in how they
resolve a free move: an ordinary test can detect a missing certificate
letter, a positive test in $G$ can play the game directly, and a
positive test in $J$ needs the invariant.
\begin{itemize}
\item For an ordinary $J$-presentation (computed without an invariant),
we use the forecasts $R_i=D\land(\neg C\lor B_{1-i})$, since a missing
certificate letter or a bad trace still witnesses $\neg C$ on
collision-free sides.
\item For a positive $G$-presentation (also computed without an
invariant), the modified-game transition of Section~\ref{sec:positive}
applies directly because $J\subset G$.
\item When $M$ halts, claim~(ii) supplies a regular positive
$J$-cover, giving positive $J$-forecasts via the same subset
simulation.
\end{itemize}

\paragraph{The lower bound.}
Suppose $M$ does not halt and a positive $K$-test recognizes this
language. Its states on the side $b(t)$ displaying only the base $t$,
with all certificate slots zero, give a vector $w(t)$ of positive
$K$-tests on terms. Indeed, we collapse the fixed blocks with a
single structural slot set and the independent slots copied from $t$.
Enlarging the subset only changes
zeros to ones. Expansion preserves the transition implications on
coloured exits as in Section~\ref{sec:positive}.

By (iii) there is no positive $K$-cover. The finite union argument
of \eqref{eq:triple} applies to $w$, since shifting $J$ up by two
places the positive test for $U'$ inside $K$,
\[
         J+2=[i+2,i+n+1]\subseteq[i+1,i+m]=K
         \qquad(m\ge n+1).
\]
We obtain $u,t_0,t_1$
with $w(u)\subseteq w(t_i)$ for both $i$. These bases and correct
certificates for the two $t_i$ give the four sides of
Section~\ref{sec:decoder}, with every slot of the empty base zero.
Both upper sides decode correctly by \eqref{eq:nomeet}. Adding
certificates or filling the
empty base only raises visible bits. Positivity thus gives all four
state inclusions, using the vector comparisons first for $\free$.
Collapsing the skeleton would give the impossible positive
$K$-presentation of the prediction game.

Finally we add the selector for $W(J)$ and encode the ordinary
alphabet as in Theorem~\ref{thm:positive}. The selector forces ordinary
minimum $n$. The exclusion of positive $K$-tests in the nonhalting
case rules out every positive presentation with fewer than $m$
priorities by compression. The two upper bounds give the claimed
minima.
\end{proof}

The same minima hold for local width. The game section excludes
$J+1$ even for ordinary tests. In the nonhalting case the other
section excludes $G+1$ for positive tests. Componentwise compression
into the respective excluded interval would be possible if every
component used fewer than $n$ priorities in the first case or
fewer than $m$ in the second. For state priorities this
compression leaves all transition implications intact.

Consider any algorithm that takes an ordinary test for an increasing
language and always returns an equivalent positive test. Its output
uses unboundedly many priorities even on inputs of ordinary and
positive minimum three. Indeed, given a bound $b$ on those inputs,
we could take $n=3$ and $m>\max(3,b)$ and run the algorithm on the
ordinary test of Theorem~\ref{thm:cost}. It would return at most $b$
priorities if the machine halts and at least $m$ otherwise, deciding
halting.

\pagebreak[3]
\section{Fixed points of the modal \texorpdfstring{$\mu$}{mu}-calculus}\label{sec:modal}

To preserve the interval in the automaton--formula correspondence
we have to account for repeated returns to a binder before a move
to a child and, in the other direction, for the dependencies created
by eliminating simultaneous fixed points. For Corollary~\ref{cor:gap}
it will matter that the interval is common to all binders.

On full ordered binary trees we use node-letter tests, positive
Boolean connectives and separate modalities $\langle e\rangle$ and
$[e]$ for each $e\in\Dir$. At $u$ both modalities for $e$
evaluate their argument at $ue$, the unique successor in that direction.
Variables denote sets of nodes. In positive normal form variables
occur positively, so a body defines a monotone function of its free
sets. The binders $\mu$ and $\nu$ take its least and greatest fixed
points. A closed formula defines the trees satisfying it at the root.
The binders have distinct names, with copies renamed apart.

We use the dependency-sensitive interval convention
of Lehtinen and Quickert~\cite[Definition~3]{LQ}. Each binder $X$
receives a priority $\Omega(X)\in J$, odd for $\mu$ and even for
$\nu$. Whenever $X$ binds outside $Y$ and a reference to $X$ occurs
free in the subformula beginning at the binder of $Y$, we require
\begin{equation}\label{eq:dependency}
                            \Omega(X)\ge\Omega(Y).
\end{equation}
The inequalities propagate along chains of dependencies. A change
of kind across a dependency forces a strict inequality. Mere nesting
of independent subformulas adds no constraint. Definability at this
index means existence of an equivalent formula admitting such a
numbering.

\begin{proposition}[Modal alternation index]\label{prop:modal}
For any interval $J$ containing both parities, the closed formulas
admitting this numbering and the alternating $J$-automata define the
same tree languages. Both translations are effective.
\end{proposition}

\subsection{From formulas to evaluation games}

In the evaluation game Eve chooses at disjunctions and Adam at
conjunctions. A modality takes its specified successor and a binder
enters its body. A return from a bound occurrence to its binder
emits the binder's priority. All other moves emit the least priority
in $J$. Letter tests and free variables in an environment are exits
with the given truth value. Every infinite play has infinitely many
returns, since all other steps descend in finite syntax.

We prove correctness by structural induction with free variables as
exits. Boolean and modal cases follow from their moves. For $\mu X.B$
let $F$ be the monotone body operation with the other free variables
fixed. Its approximants are
\[
 U_0=\varnothing,\qquad U_{\alpha+1}=F(U_\alpha),\qquad
 U_\lambda=\bigcup_{\alpha<\lambda}U_\alpha\quad(\lambda\text{ a limit}).
\]
They increase and stabilize by cardinality, since a strict successor
stage must add a new node. Every prefixed set $S$ with $F(S)\subseteq S$
contains every stage, so the stable set $U$ is the least fixed point.
These same arguments give monotonicity in positive parameters,
including through nested fixed points.

If a node first enters at stage $\alpha+1$, induction gives Eve a
winning strategy for the body with $X$ interpreted by $U_\alpha$.
A return to $X$ under this strategy must be at a node of strictly
smaller entry stage. Repeating the argument therefore allows only
finitely many returns, after which the winning body strategy decides
the play. Outside $U$, Adam wins the body with $X$ interpreted by $U$
since $F(U)=U$. He restarts at each return, still outside $U$.

To see what happens with infinitely many returns to $X$, consider
any return to another binder $Y$ in the body followed later by a
return to $X$. To leave the syntax subtree rooted at the binder of
$Y$ the play must reference a variable bound strictly outside it.
That occurrence is free in the subformula at $Y$, giving
\eqref{eq:dependency} from the outer binder to $Y$. Repeating at
successive enclosing binders gives a chain ending at $X$. References
to variables of the external environment terminate the play and
cannot intervene. Thus each such $Y$ has priority at most $\Omega(X)$.
Infinitely many returns to $X$ make its odd priority the recurring
maximum. Adam wins also in this case.

For $\nu X.B$ we iterate $F$ from the whole node set, taking
intersections at limits. The stable set contains every postfixed set.
At a node first removed at a successor stage Adam has a body strategy
decreasing the removal stage at every return. Inside the greatest
fixed point Eve uses that set for $X$ after every return.
If returns are infinite, the same dependency argument gives the
even maximum $\Omega(X)$. This completes the induction.

\subsection{Eliminating moves that stay at a node}

The evaluation game can make arbitrarily many moves without descending
in the input. For each control and current letter we consider the
local game up to the first descent. A descending exit records its
direction, new control and the maximum priority since local entry,
including the descending move. Finite control suffices to track this
maximum. A play staying local forever must still be judged by the
actual sequence of move priorities. Using the running maximum as the
payoff would retain an irrelevant finite prefix.

For each subset $S$ of the finite exit alphabet we solve the finite
game in which exactly the exits in $S$ succeed, with the original
terminal outcomes and local infinite payoff. The transition is the
disjunction, over winning sets $S$, of the conjunction of their atoms.

A winning strategy in the original game can offer its set of reachable
exits at the current history, since it wins the corresponding local
game. A witnessing history for each chosen exit lets the simulation
continue. Conversely, given an offered winning set, Eve can follow a
witnessing local strategy. Any exit reached belongs to the set and
can serve as Adam's reply in the collapsed game. If play stays local
forever, the strategy wins. On infinitely
many descents the route maxima preserve the recurring maximum as
before, even though finite route lengths need not be uniformly bounded.
This yields an alternating $J$-automaton, including for unguarded
formulas.

\subsection{From automata to systems of fixed points}

The states of highest remaining priority form a natural recursive
boundary: infinitely many returns to that group decide the winner by
its parity, whereas after a last visit the lower-priority subgame
settles the tail.

We use state priorities, copying successor controls to store move
colours if needed. With one variable $X_q$ per state, the one-step
modal expression for $q$ is
\[
    \bigvee_{s\in\Sigma}
       \Bigl(P_s\ \land\
          \delta(q,s)\bigl[(e,r)\leftarrow\langle e\rangle X_r\bigr]\Bigr),
\]
where $P_s$ tests the letter $s$ and the substitution is simultaneous
over successor atoms. Some states may already be exits denoting given
sets of nodes. We proceed by induction on the remaining priority
levels. With none left only the exit variables are needed.

Let $h$ be the highest remaining priority and $Q_h$ the set of its
states. Treating $Q_h$ as exits with parameter tuple
$X=(X_q)_{q\in Q_h}$ gives inductive formulas for all lower states, so
taking one transition step at each $q\in Q_h$ and substituting those
lower formulas for lower successors defines a monotone operator $F(X)$
on tuples of node sets. Taking its simultaneous least fixed point for
odd $h$ and greatest fixed point for even $h$, we substitute the
resulting tuple back into the $Q_h$ exits of the lower formulas.

For odd $h$ the increasing approximants are taken componentwise.
If a node first enters a component at stage $\alpha+1$, Eve wins
the one-step and lower game with returns to $Q_h$ valued at stage
$\alpha$. Each return strictly decreases the entry stage. Outside the fixed
point Adam repeatedly uses the fixed-point interpretation, staying
outside at every return. If returns cease the last game decides, and
if they continue forever Adam wins since $h$ is the highest active
priority. For even $h$ the decreasing approximants give Adam the
strict descent outside the greatest fixed point, while Eve wins
inside by restarting at each return and winning infinite returns
by parity. States removed at earlier induction steps remain terminal
exits throughout. The tuple formulas therefore describe the winning
node sets.

\subsection{Scalar elimination and the interval}

Scalar elimination gives the right sets of nodes. We must also check
that the dependencies it creates respect the priority interval.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:modal}]
We split a simultaneous block into $x,y$, either of which may still
be a tuple, with right sides $f(x,y),g(x,y)$. For least fixed points
we set
\[
        b(x)=\mu y.\,g(x,y),\qquad
        a=\mu x.\,f(x,b(x)).
\]
Then $(a,b(a))$ is fixed. If $(u,v)$ is prefixed, then $b(u)\subseteq v$
and $f(u,b(u))\subseteq f(u,v)\subseteq u$. Hence $a\subseteq u$,
and monotonicity of $b$ gives $b(a)\subseteq b(u)\subseteq v$.
All inclusions are componentwise. The argument for greatest fixed
points uses $\nu$ in both places and postfixed pairs, with every
inclusion reversed. Induction on the block size yields scalar formulas.

Each binder obtained from a block inherits its original priority.
During the construction the only free state parameters of a lower
formula come from blocks still treated as exits. Substitution is
capture avoiding.
An expression inserted for a higher block beneath a lower binder has
no free reference to that lower binder, since its free parameters
come only from its own or higher blocks. Dependencies on outer
parameters therefore respect \eqref{eq:dependency}, and any new
dependencies within an eliminated block have equal priorities.
The initial state's formula is closed and has the required index.
Together with the evaluation-game construction this proves both
effective translations.
\end{proof}

Given an unrestricted closed formula one can choose an interval large
enough to number its binders, for example by assigning priorities
from inside out and increasing as needed for parity. Conversely an
unrestricted input automaton can be translated using any interval
containing its priorities and both parities. Thus the fixed-interval
definability problem for closed formulas on these trees is recursively
enumerable complete for every $|J|\ge3$. The distinction in
Section~\ref{sec:gap} also holds for the minimum width of one common
dependency-respecting priority interval, allowing either starting parity.
Compressing the priorities in order as in that proof preserves the
dependency inequalities.
A numbering of width one, including the case of no binders, would
also fit into a two-priority interval. Thus restricting
Proposition~\ref{prop:modal} to intervals containing both parities
loses nothing in the gap argument.

\paragraph{Counting changes on a chain.}
Another measure counts the largest number of blocks of like binders
on a single dependency chain, with a lone binder counting as one
(see~\cite{BW}). For instance, a conjunction of two independent
one-binder formulas of opposite kinds has chain measure one but
requires two priorities for this syntax. For our binary-tree
family the \emph{minimum} chain measure is exactly $n$ in both cases.
For the upper bound we translate components in reverse topological
order, substituting closed formulas for exits to already translated
components. No dependency crosses such an exit. Each component admits
$n$ consecutive priorities, so a chain has at most $n$ blocks.

For the converse, suppose every chain has at most $n-1$ blocks.
Working from inside out, we give $X$ the least priority of its parity
at least $i+1$ and at least all priorities of inner binders $Y$ with
$X$ free at the binder of $Y$. This priority is at most $i+1$ plus
the largest block count of a chain starting at $X$. Indeed, a binder
without such a $Y$ gets at most $i+2$. Otherwise, for a $Y$ maximizing
$\Omega(Y)$ among these inner binders, extending a chain from $Y$
outwards by $X$ adds a block exactly when the priority must increase
by one.
Thus the whole formula fits into $I=[i+1,i+n]$, a contradiction.
The gap therefore concerns the common interval even for formulas.

\paragraph{Positive occurrences of the letter.}
On full ordered binary trees with a single proposition $p$ encoding
the letter, Theorems~\ref{thm:positive} and~\ref{thm:cost} hold verbatim
for definability by a formula positive in $p$ at the prescribed index.
To translate a positive test we use $\delta_0\lor(p\land\delta_1)$ in
each one-step expression. Scalar elimination preserves positivity.

In the converse direction consider a positive formula and any set
of successful exits in the local game of Section~\ref{sec:modal}.
Changing the local bit from $0$ to $1$ can only turn losing terminals
into winning ones. Hence every winning exit set for $0$ is winning
for $1$, which gives the required implication between transitions.
For a singleton interval the same translations apply with both
terminal outcomes kept as constants, without using absorbing states
of the missing parity. This argument uses the named successors of
this section.

For Theorem~\ref{thm:cost} the minimum block counts on dependency
chains also equal the corresponding minimum widths. A smaller
count would give a numbering in the excluded interval $J+1$ or
$G+1$ by the inside-out construction above. Renumbering leaves
positive occurrences of $p$ unchanged. This contrasts with
Corollary~\ref{cor:gap}, where the minimum chain count is constant.

\section{One relation and arbitrary branching}\label{sec:frames}

In a Kripke structure a modality can have several successors, or
none. Simply replacing a named direction by an existential modality
can destroy equivalence. As in the example of Lehtinen and
Quickert~\cite{LQ}, $\Diamond p\land\Diamond\neg p$ is always false
on a functional relation and may be true with two successors. Even
agreement about the next letter would say little about the rest of
a computation.

Several controls in our reduction may consult the same argument.
We shall arrange agreement of their answers where needed, first
on labelled structures with two serial relations. We can then encode
labels and directions by finite chains in one relation and recover
the binary trees within the outdegree bound. Neither step requires
a test of functionality.

\begin{theorem}[Modal index on Kripke structures]\label{thm:frames}
Fix a finite interval $J$ with $|J|\ge3$. For closed modal
$\mu$-calculus formulas with one accessibility relation, it is
recursively enumerable complete under computable many-one reductions
to decide equivalence over all pointed Kripke structures to a formula
admitting a numbering in $J$ as in \eqref{eq:dependency}. This holds
even without proposition letters, and also if equivalence is tested
only on structures of outdegree at most two. In either setting one
may further restrict to finite structures. For each $n\ge3$ the
distinction between minimum interval widths $n$ and $n+1$ remains
undecidable here as well, even when equivalent input formulas
in both $[0,n]$ and $[1,n+1]$ are supplied.
\end{theorem}

For now we allow two relations and a finite alphabet of labels. A
\emph{serial} structure has at least one successor of each kind at
each point. On such structures an address $w$ denotes the nonempty
family of endpoints obtained by following its sequence of relations.
Write $\langle w\rangle$ and $[w]$ for existential and universal choice of
an endpoint. We reason on the unfolding, so different histories are
different occurrences. A \emph{functional} unfolding has one successor
of each kind and is just a labelled full ordered binary tree.

\subsection{Modal tests and equivalence}

We first establish the upper bound, including for finite models.
A modal test uses atoms $\langle e\rangle q$ and $[e]q$ in positive
transition formulas. At the former Eve chooses the successor and at
the latter Adam does. The player required to move loses if there is
no such successor. The translations of Section~\ref{sec:modal} apply
to these tests with the same priorities. The local game stops just
\emph{before} the choice of successor, retaining the modality, state
and route maximum as the exit atom. Thus the local construction is
finite even at a point with infinitely many successors. In the other
translation each variable in the one-step expression carries the
indicated modality. The two approximant arguments apply to sets of
points without any change to dependencies. In particular truth
is preserved by unfolding, since histories in the game lift and
project with the same moves and priorities.

For equivalence we translate a formula for the symmetric difference
into a test. In a satisfying structure it suffices to retain at each
point the edges chosen by a single positional winning strategy at
its existential modal choices on the winning region. The number of edges needed per
point is bounded by the number of such choices in the finite control.
All relevant Eve moves remain available and Adam has only lost moves.
We unfold the result, using a fixed positive number of child slots
for each relation and marking absent slots in the node label. A
diamond becomes a disjunction over the present slots, a box a
conjunction. A fixed finite block with one leaf per slot implements
this test on a binary tree, ignoring surplus leaves and data below
absent slots. Conversely every such tree describes a structure.
Section~\ref{sec:enumerate} decides emptiness and in the nonempty
case supplies a regular tree. Folding its finitely many block types
with the indicated edges gives a finite separating structure. This
also proves the assertion about finite structures. For outdegree at
most two, two slots suffice directly for the single relation, with
the same decoding and folding argument. Enumerating formulas with
a numbering in $J$ now gives the upper bound.

\subsection{Extending the cover on serial structures}\label{sec:serialcover}

Suppose two realizations of an address supply $\{0\}$ and $\{1\}$.
A diamond for each query would give both bits, although each
realization is completely determined. We need to preserve uniqueness
for determined arguments and nonemptiness on the enlarged domain.

We seek modal tests for $U^*,V_0^*,V_1^*$ over the term alphabet
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On functional unfoldings these tests give $U,V_0,V_1$ of
Theorem~\ref{thm:cover}. On all serial structures the two $V_i^*$
are disjoint subsets of $U^*$.
\item The test for $U^*$ uses $J$. All three tests are computable
from the original instance.
\item If the machine halts, modal $J$-tests $X_i^*$ give a cover
\eqref{eq:cover} on \emph{all} serial structures.
\end{enumerate}
For (iii) we shall select one successful bit on each valid term,
even a neutral term allowing both. On enlarged terms at least one
bit must succeed.

\paragraph{Combining several answers.}
For a nonempty family of nonempty bit sets $Y_z$ we take all possible
disjunctions obtained by choosing one bit from each set. Thus
\begin{equation}\label{eq:join}
 \begin{aligned}
  1\text{ is possible}\quad &\iff\quad \exists z\ (1\in Y_z),\\
  0\text{ is possible}\quad &\iff\quad \forall z\ (0\in Y_z).
 \end{aligned}
\end{equation}
This operation preserves nonemptiness, sends a family of singletons
to a singleton, and acts as the identity on a one-member family.
In the example above it gives $\{1\}$. Whenever an address supplies
one argument we apply \eqref{eq:join} over its endpoints. This includes
the child of a negation, the objects below a leaf header, the game
roots below an operation header and the arguments attached to
individual game nodes. For negation we combine first and then exchange
the bits.

\paragraph{Words.}
The block addresses are those of Section~\ref{sec:wordtrees}. At a
marker root the owner of each game position chooses both a direction
and a successor in it. A bit slot makes an existential choice of a
marker root at that address followed by this game. This defines one
Boolean value per slot, tested in $J$. A word path follows a continuation
at each block until the stop tag, with distinct tags for continuing
and stopping as before. The enlarged leaf condition
requires that \emph{every} word path stop and, on each path, some
tagged lower word for a vertex be witnessed by the true bits.

Paths with a common prefix may need different lower witnesses. We
therefore track the subset of states of the finite word automaton
reachable by supported guesses. At each block we may claim any
subset of the next reachable states by exhibiting for each a predecessor
in the current subset, an allowed transition and the required true
bits. The claimed subset passes universally to all continuations.
At a stop it must meet the accepting states. An endless search has
odd priority. By induction along a path, underestimation cannot turn
failure into success. Passing the whole reachable set works whenever
all paths pass, using only positive bit queries.

For original leaves the unrestricted test requires the original
format on every path. It checks the exact downsets using both truth
values, and the fixed internal labels and padding at every prescribed
address, universally for fixed subtrees. The letter at each block is
then unique. Each path supplies the possible bits of its legal word
as in Section~\ref{sec:separation}. Combining them by \eqref{eq:join}
amounts to asking for some path outside $T$ and for all paths outside
$S$, respectively, with $S,T$ read on the decoded words. Ordinary
finite word control makes both tests effective.

When the machine halts, the two upward word tests of
Theorem~\ref{thm:cover} supply the successful bits on each enlarged
path. We combine these by the same rule. For $1$ we seek a path with
a supported word of the invariant class. For $0$ the universal subset
construction above tests the other class. Every path has
a successful bit. On original paths the bit is unique and allowed.
Consequently the combined answer is nonempty on enlarged leaves
and unique and allowed on original leaves.

\paragraph{Games and calls.}
The check of format and absence of infinite chains of calls is
universal, including every realization of every structural address.
For $U^*$ it uses enlarged leaves and for validity original leaves.
As before, the former test uses $J$. At a game node there are now two nonempty
families of continuations. A marking chooses a direction, never an
individual successor. For a fixed marking, $E$ quantifies over all
paths respecting the marked directions at Eve nodes, and $A$ over
some path respecting them at Adam nodes. Once a direction is fixed,
all its realizations are available to the path. These two tests and
their complements still use the branch tests of
Section~\ref{sec:separation} with the corresponding boxes and diamonds.

Possible sets on valid terms are still defined by well-founded
recursion. Although there may now be uncountably many occurrences,
the same ordinal rank construction applies to the set of all finite
histories, since an unranked occurrence at stabilization would have
an unranked child. Combining the attached arguments by \eqref{eq:join}
gives the allowed
markings at each node. The possibility table of
Section~\ref{sec:separation} has the following precise interpretation.
For $E=1$, Eve chooses an allowed direction at her nodes and Adam
chooses its realization. At his nodes he chooses both. For $A=0$
the players exchange roles and Adam must win with odd parity. Strategies
choosing directions in these games extend to markings on the
unfolding, since the history specifies each visited occurrence.
For $E=0$ or $A=1$ a single witnessing path with allowed directions
at the constrained nodes suffices. Thus all four possibilities are
modal tests with unrestricted priorities.

For exact-set queries any complementation takes place on the games
with displayed allowed sets, before calls are introduced.
At a combined argument the exact answer is $\{0\}$ if all endpoints
give $\{0\}$, and $\{1\}$ if some endpoint gives $\{1\}$. It is
$\Dir$ if all endpoints give $\{0\}$ or $\Dir$ and at least one
gives $\Dir$. These three tests use only positive calls for exact
sets. We define $V_i^*$ by validity and final set $\{i\}$. On a
functional unfolding all combinations are unary, recovering the
original semantics. This proves (i) and (ii).

For (iii) we use the two successful-bit tests at leaves and implement
\eqref{eq:join} at calls by a diamond for $1$ and a box for $0$.
At a game node the fixed-marking test for the requested result guesses
a marking bit and checks it by a separate conjunct. The final tests
are intersected with $U^*$.

By induction each enlarged argument has at least one successful bit.
Choosing one at every node, with the smaller in a tie, gives a marking
for which one of the two game outcomes holds. The same marking can
be used at every query, proving coverage. On valid arguments the
successful bit is unique and allowed by induction. Thus every winning
evaluation must use the same bit at each queried occurrence,
regardless of the control making the query. The two fixed-marking
outcomes are complementary, so the successful bit is again unique
and allowed. This proves the exclusions on $V_i^*$ and completes
the construction of the cover.

\subsection{From a serial cover to a total modal test}\label{sec:serialside}

We need one decoded side per game position, even when the address
$10$ of its root has several endpoints. Combining them into one
side structure lets us evaluate the base and both certificate
projections on the same unfolding. On functional unfoldings we shall
recover the product-alphabet construction of Section~\ref{sec:total}.

\paragraph{Certificates and the side at a position.}
We take modal presentations of $V_i^*$ in disjunctive normal form,
with sinks for constants. A certificate letter again lists one clause
per state. We require every trace to win and allow a trace to follow
\emph{every} successor in the indicated direction, even at a diamond.
This stronger rule is sufficient on serial structures. From a correct
table Eve can choose any realization at a
diamond, and all replies at boxes are checked. Completeness of this
rule is needed only on functional unfoldings, where it follows from
positional determinacy. The test is still co-\Buchi{}, since a bad
trace is witnessed by one path, one trace of states and an odd
recurring maximum.

The side structure has a new root, even if $10$ has many endpoints.
Let $w_e$ be the block address of continuation $e$ in
Section~\ref{sec:decoder}. The $e$-successors of the root are
\emph{all} endpoints of $10w_e$ from the skeleton position.
At subsequent points they are all endpoints of $w_e$ from that point. For a bit address $w$
we ask whether some endpoint of $10w$ at the root, or of $w$ thereafter,
wins the $J$-game on the second coordinate, with the owner choosing the
realization. This gives a single bit vector at each side point.
Two control modes distinguish the first block from subsequent blocks.
Each modal move expands into a fixed finite string of modalities.

On this serial structure we interpret $\Col,D,C,B_i$ and the decoder
table of Section~\ref{sec:decoder}, with $U^*$ in place of $U$ and
the certificate check just described. An existential search detects
collisions and discrepancies, and a universal traversal checks coverage.
On a full collision-free track there is one letter at each point. Guessing that
letter with a positive bit check implements a test on the track,
with its boxes and diamonds interpreted on the side structure.
In particular, if $D$ and $C$ hold without collision, both certificate
projections satisfy their respective $V_i^*$ on the \emph{same}
underlying structure. If neither discrepancy holds, both projections
agree with the base at every reachable point, contradicting
disjointness. The table is therefore exhaustive. With a cover, the
same formulas \eqref{eq:predicates} using $X_i^*$ supply the required
forecasts. These arguments use soundness of certificates alone.

\pagebreak[3]
\paragraph{The game on the skeleton.}
The addresses $00,01$ give the two families of next positions.
Eve chooses a direction at her nodes, and at Adam's nodes the four
rules of Section~\ref{sec:prediction} govern that choice. Whenever
play continues, \emph{Eve} chooses a realization of the selected
direction, even after an Adam choice. The path condition \eqref{eq:path}
ranges over all underlying paths, allowing every realization. The
bottom and top rules still apply to the whole skeleton. This gives
an effective modal test independently of a cover. For example, a
free choice at an Adam node in the modified game uses
$\langle 00\rangle q\land\langle 01\rangle q$ with the current game priority.

When the machine halts we use the serial cover in the forecast test.
Eve chooses a realization in both $N_i$ and $Z_i$ so that her winning
strategy resolves all these choices. Fixing one forecast at each free
occurrence then determines a \emph{unique} predicted continuation from
each history reached under her strategy, so an accepting word run can
be followed up to the next departure.
Conversely Adam's winning strategy in the modified game works
against every realization Eve might choose. Following it produces
either a finite loss for Eve or an odd path, hence only finitely
many restarts under \eqref{eq:path}. This proves the two simulations
of Lemma~\ref{lem:forecasts} with the same priorities. Let $L^*$ be
the resulting property on serial structures. It has a modal $J$-test
if the machine halts.

On functional unfoldings the presentations of $V_i^*$ restrict to
ordinary alternating presentations of $V_i$. When boxes and diamonds
become named moves we retain the original clause indices, even for
clauses that now coincide. Thus the certificate alphabets and blocks
above are those obtained by using these very presentations
in Lemma~\ref{lem:decoder}. All quantifiers over realizations of a
direction become trivial. Thus the restriction of $L^*$ is exactly
$L$ of Section~\ref{sec:total}. If there were a modal $J$-test on
all serial structures, replacing each box and diamond by the named
successor move on this restriction would give a $J$-test for $L$.
By Theorem~\ref{thm:total} this forces halting.

\subsection{Removing labels and direction names}\label{sec:unlabelled}

A finite chain can record a point's label and incoming direction.
To leave room for it we put the two children behind a new branching
point. Since formulas must agree even off the encodings, we begin
by interpreting the code on arbitrary structures.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:frames}]
For a finite label alphabet $\Gamma$ we enumerate the pairs in
$\Dir\times\Gamma$ by $0,\ldots,r-1$. Over one relation and with no
proposition letters we define
\[
 T_0=\Box\bot,\qquad T_{k+1}=\Diamond T_k\land\Box T_k,\qquad
 P=\Diamond^{r}\top .
\]
A chain of height $k$ satisfies $T_k$ at its head. A point is live
if it satisfies $P$. Its incoming direction and label are given by
the least $k<r$ with $\Diamond T_k$, using a fixed default if there
is none. These tests and their negations are finite modal tests.

From a live point relation $e$ leads to all live points of incoming
direction $e$ reachable in \emph{two} steps. Writing $P_e$ for
liveness together with this incoming tag, we translate modalities by
\[
 \langle e\rangle B\ \mapsto\ \Diamond\Diamond(P_e\land B'),
 \qquad [e]B\ \mapsto\ \Box\Box(\neg P_e\lor B'),
\]
where $B'$ is the translation of $B$. We require a live root and
both relations to be nonempty at every point reachable by the decoded
relations. This is expressed by the guard
\[
  \nu X.\bigl(P\land\Diamond\Diamond P_0\land\Diamond\Diamond P_1
                  \land\Box\Box(\neg P\lor X)\bigr).
\]
It inspects only live points reachable by the decoded steps.
There the translation evaluates the decoded serial structure. Indeed
the two modal clauses have precisely its successor semantics, and
each fixed-point approximant restricts to the corresponding
approximant on the decoded reachable set by transfinite induction.
Conjoining the guard ensures rejection outside it. The tag tests
have no binders and the closed guard adds no dependencies to the
translated formula.

In the encoding of a labelled full ordered binary tree, each node
$u$ has two successors. One is a new branching point leading to the
two original children of $u$. The other is the head of a fresh chain
of height $k$ coding the incoming direction and label of $u$, with
incoming direction $0$ at the root. The original nodes and
branching points are live. No point on a marker chain is live.
A branching point has no finite height, so only the chain supplies
a marker at $u$. Branching points occur at odd depths and are
never reached from the root by decoded steps. The live endpoints two
steps from $u$ are exactly the two original children. The decoded
structure therefore recovers the tree, and the encoding has outdegree
at most two.

Dead ends matter here. With a single serial relation and no propositions,
the full relation between any two nonempty models is a bisimulation.

Any modal $J$-test on these encodings pulls back to an alternating
$J$-test on the tree. We store the incoming direction in finite
control. At an original node and its branching point, diamonds and
boxes expand into disjunctions and conjunctions over actual successors.
The marker contribution is a constant for each entering state and $k$,
since there is no return from a chain. We can therefore collapse the
two steps by \eqref{eq:collapse}, keeping each route maximum. Even if
a proposed equivalent formula may use extra proposition letters, we
can fix them all to false on the encodings. This proves the converse also against
such formulas. A proposed equivalence limited to finite structures
already holds on all structures of the specified outdegree by the
finite separating model argument above.

Applying the translation to $L^*$ now gives the many-one reduction.
A halting machine gives a $J$-formula on all structures, and any such
formula pulls back to a $J$-test for $L$.

Finally, for $J=[0,n-1]$ the serial test before any cover is supplied
has the same component bounds as in Corollary~\ref{cor:gap}.
The tests of $V_i^*$ enter only through supplied tables, and the
trace check has a co-\Buchi{} pair. Replacing moves by strings
of modalities does not add any return between components. Hence we
can use either $[0,n]$ or $[1,n+1]$. The guard has just one even
binder, independent of the simulation. Thus the coding preserves
both bounds and also the bound $J$ in the halting case. Pullback to
functional trees gives both lower bounds of
Corollary~\ref{cor:gap}, proving the asserted gap.
\end{proof}

\paragraph{The branching threshold.}
The bound is sharp. At outdegree at most one every closed formula
has an equivalent in $[1,2]$, even with proposition letters. Indeed,
the unfolding is a finite or infinite word over valuations of the
finitely many letters in the formula. On finite words we compute
the winning state set backwards, starting with false diamonds and
true boxes at the last position. This gives a regular finite-word
language. Reversing the automaton lets us read forwards, advancing
by diamonds with odd priority. A successful stop requires a last
letter completing an accepting run, with finality checked by $\Box\bot$.

On an infinite word the two modalities coincide. We guess the tables
of Section~\ref{sec:present} for this single direction and use the
deterministic monitor of Section~\ref{sec:safra} to rule out bad
traces. Guessing an even ceiling and a cutoff reduces the resulting
nondeterministic parity word automaton to a \Buchi{} automaton.
A diamond at every step makes this part reject finite words.
Translating the disjunction of the two tests back gives the required
formula. Applying the argument to the complement and dualizing gives
$[0,1]$ as well.
Thus two successors are necessary for the hardness above.

\subsection{One proposition letter}\label{sec:positiveframes}

The relation alone carries the structural information. We can reserve
one proposition letter for the bits whose positive use is at issue.
Increasing its valuation leaves the decoded labels and directions
unchanged.

\begin{corollary}\label{cor:positiveframes}
For each $J$ of width at least three, let the input be a closed
one-relation formula numbered in $J$ and monotone in its only
proposition letter $p$. Deciding whether it is equivalent to a
formula numbered in $J$ and positive in $p$ is recursively enumerable
complete in each of the four settings of Theorem~\ref{thm:frames}.
\end{corollary}

\begin{proof}
On the serial structures of Section~\ref{sec:serialside} we replace
only the marker games of the outer decoder by queries of $p$.
At the new side root the bit at address $w$ is the truth of
$\langle 10w\rangle p$ at the original skeleton position. At subsequent
side points it is the truth of $\langle w\rangle p$ there. This gives
one truth value per slot. On functional unfoldings the resulting
property is exactly $H$ from
Section~\ref{sec:positive}, using the corresponding presentations
of the certificate automata.

The ordinary $J$-test for $H$ works on the new side structure.
On a collision-free side a missing letter is witnessed at one
point by the failure of all its bit queries. A bad certificate trace
is witnessed along one path through the side structure, since even
diamond steps of a certificate check all realizations. Thus the
two tests implementing $\neg C$ still fit in $J$. The forecasts
of Section~\ref{sec:positive} and the realization rule of
Section~\ref{sec:serialside} apply unchanged. The positive test
using one more priority works as well, with $Y_e$ now choosing
a realization existentially. This proves monotonicity. In the
halting case the serial cover gives a positive $J$-test, since
every track guess is verified with a positive bit query.

We encode the ordinary letters and directions by the chains of
Section~\ref{sec:unlabelled}, retaining $p$ at the decoded points.
Neither the guard nor the tags depend on $p$. Translation of the
positive tests thus gives positive formulas, using the positive
one-step expression of Section~\ref{sec:modal}. Conversely, on
canonical encodings we set $p$ false at all auxiliary points and
retain its prescribed value at original nodes. A positive formula in $J$
pulls back to a positive $J$-test for $H$. Indeed the local games
are increasing in the bit at the original node and the second step
of each block has constant auxiliary data. The finite separating
model argument again allows a restriction to finite structures.
The substitution in Section~\ref{sec:positive} now forces halting.
Enumeration and equivalence give the upper bound. The monotonicity
promise itself is decidable by checking, with a fresh letter $q$,
the validity of $\varphi(p)\to\varphi(p\lor q)$ over the specified structures.
Every pair of comparable valuations of $p$ arises this way.
\end{proof}

\subsection{Arbitrary positive gaps on one relation}\label{sec:costframes}

On a branching structure the base and the two certificate projections
must be compared on the same unfolding; otherwise the absence of a
common lower bound on trees says nothing about the three modal tests.

\begin{corollary}[Arbitrary positive gaps on one relation]\label{cor:costframes}
Fix $J=[i,i+n-1]$ and $G=[i,i+m-1]$ with $3\le n<m$. In each of the
four single-relation settings of Theorem~\ref{thm:frames}, with one
proposition letter $p$, there is an effective map sending each
deterministic machine $M$ to a pair of equivalent closed formulas
monotone in $p$: an ordinary presentation numbered in $J$ and a
positive presentation numbered in $G$. Their ordinary minimum
common-interval width is always $n$, whereas their positive minimum
common-interval width is $n$ if $M$ halts and $m$ otherwise, making it
undecidable which value occurs. The corresponding minimum
dependency-chain block counts equal the minimum common-interval widths.
\end{corollary}

\begin{proof}
\emph{Exposed subsets on a fixed unfolding.}
Set $K=G+1$. On a fixed serial unfolding we compare two labellings by
the full order of Section~\ref{sec:cost}: equality of all structural
letters together with pointwise inclusion of the subset coordinate.
The order compares subsets at every address, while term evaluation
uses them only at word-block roots. Because the path tests and subset
construction for serial covers query these subsets directly, the
enlarged domain $U'$ retains a positive $J$-test and the two forced
sets remain modal languages of unrestricted priorities.

To establish the no-common-lower-bound property, we construct the
upward cover (not required to be regular) by letting each word path
supply the bits of the supported lower vertices determined by equality
of remaining counts. Combining paths and argument occurrences
by~\eqref{eq:join} preserves nonemptiness and inclusion whenever any
exposed subset grows. At a marked game we take all outcomes over the
allowed markings on the unfolding under the serial realization rules,
so enlarging the subsets preserves every previously valid marking. By
well-founded induction on calls, the selected sets on original terms
stay singletons contained in the possible sets; in particular, no
member of the enlarged domain $U'$ can lie below both forced sets on
the same unfolding, giving the serial analogue of~\eqref{eq:nomeet}.
When $M$ halts, the regular invariant independently supplies a modal
positive $J$-cover via the serial aggregation of
Section~\ref{sec:serialcover} (which preserves uniqueness on original
terms and nonemptiness on enlarged terms while querying the exposed
subsets only positively).

\emph{The three upper bounds.}
On the common side structure each independent bit slot is read by the
existential $p$-query from the single-relation encoding, so the subset
simulation has the exact exposed subset available at every use. The
modified discrepancy search detects a failure of the base order at
some reachable node. Suppose that $D$ and $C$ hold on a
collision-free side. Each certificate is checked against every
realization of a direction, so both projections satisfy their
respective forced-value tests on this same unfolding. If both
discrepancy tests fail, the base $t\in U'$ lies below both
certificate projections $t_i\in V'_i$ on the same unfolding,
contradicting the serial analogue of~\eqref{eq:nomeet}. Hence $B_0\lor B_1$ holds whenever $D\land C$
holds without collision; if instead $C\land\neg D$ holds, the decoder
returns $\stopper$, regardless of the discrepancy tests.

The upward cover is used only to establish~\eqref{eq:nomeet}. The
three upper bounds then follow exactly as in Section~\ref{sec:cost}:
the ordinary $J$-presentation uses the explicit forecasts
$R_i=D\land(\neg C\lor B_{1-i})$, the positive $G$-presentation
implements the modified game directly, and when $M$ halts the modal
positive $J$-cover supplies positive forecasts in $J$. The selector
uses an ordinary root label and a diamond in direction~$0$ to the
chosen test, while in the $W(J)$ test the owner selects both direction
and realization; the chain coding preserves all three bounds.

\emph{Pullback lower bounds and chain counts.}
Restricted to functional unfoldings, this construction recovers the
two sections of the binary-tree reduction of Section~\ref{sec:cost}
before its binary alphabet coding, with the modal certificate automata
presenting the two forced sets. Pullback therefore yields both lower
bounds: the $W(J)$ section excludes $J+1$ even for ordinary tests,
fixing the ordinary minimum width at $n$, while whenever $M$ does not
halt the remaining section excludes every positive $K$-test, ruling
out any positive presentation of width below $m$. The finite
separating model argument applies to each candidate as before.
Finally, the dependency-respecting renumbering of
Section~\ref{sec:modal} preserves positivity: an ordinary chain bound
below $n$ would yield a numbering in $J+1$, contradicting the game
section; in the nonhalting case, a positive chain bound below $m$
would similarly yield a positive numbering in $K=G+1$, while in the
halting case the ordinary lower bound already suffices. Thus the
minimum dependency-chain block counts match the minimum
common-interval widths in both cases.
\end{proof}

At outdegree at most one the word construction also gives positive
equivalents in both two-priority intervals for every formula monotone
in $p$. If we assume monotonicity only on finite structures, we apply
the finite separating model argument to the implication with $q$ above,
using one child slot, extending monotonicity to all structures of
outdegree at most one. In both word automata for $[1,2]$ we may now
guess a smaller or equal bit at every step; each successful run uses
one guess per position and hence gives a single valuation on the
unfolding, even if repeated visits to a point of the original structure
give different guesses. For $[0,1]$ we complement both the answer and
the input bit as in Theorem~\ref{thm:positive}.

\paragraph{Concluding remarks.}
The opening question allows any number of states in exchange for
one priority. A halting bound lets a finite control recognize an
invariant and supply forecasts. The language itself is fixed before
any bound is known, down to its behaviour on malformed encodings.
Conversely, however many states a proposed $J$-recognizer has, it
makes only finitely many observations on side trees. Unless they yield
a cover, the shared certificates give four comparisons contradicting
strictness.

For positive recognition even fixing the ordinary minimum at three
leaves the positive minimum unbounded. With one accessibility relation
both obstructions persist on structures of outdegree at most two. At
outdegree at most one the unfolding is a word.

\section{What the finite checks establish}\label{sec:checks}

Two small changes illustrate the sensitivity of the constructions.
Without the path condition, restarts could reward every turn around
the odd loop of Section~\ref{sec:prediction}. Identifying exits that
have the same destination but different route maxima can change the
parity of an infinite play. The companion program compares finite
implementations of these and related constructions.

\paragraph{Strategies and finite words.}
The program compares the game solver with enumeration of positional
strategies and their eventual cycles, and the named-tree construction
with runs on ultimately periodic relation words. On configurations
it checks bounded tape steps, closure under inverse steps, deletion
of unary loops and the use of a single tag along an entire word.
For the marking operations it enumerates strategies on finite graphs.
For the two walks it checks the order calculation on finite families
of subsets.

\paragraph{Infinite paths of finite presentations.}
The program tests the path condition in two ways. One search first
computes reachability in the unrestricted graph; for each odd ceiling
it then searches the reachable vertices of priority at most that
ceiling for a cyclic strongly connected component containing both a
ceiling vertex and a free vertex.
The other guesses a violating path by a \Buchi{} test. With the
condition imposed, the program compares the restarted simulation
with the direct game. The example in Section~\ref{sec:prediction} also
tests the effect of dropping it. For a supplied certificate the
program compares all-trace acceptance with the absence of a guessed
bad trace.

\paragraph{Substitution and fixed points.}
On sampled depth-two blocks the program compares the uncontracted
and contracted moves on all valuations of their distinct coloured
exits. It checks the two implications of \eqref{eq:sandwich} and an
example where no common lower labelling realizes the intermediate
answer. A combined test for $[0,2]$ uses one explicit cover with
finite graph presentations, including the two possible exceptions
at different positions. The fixed-point comparison evaluates finite
systems simultaneously, in two scalar orders and as parity games.
For serial structures a separate check enumerates disjunctions of
possible bits and compares enumeration of markings on small graphs
with the games that separate direction choice from its realization.
For positive recognition the program compares the ordinary forecast
table and the positive Adam transition with their intended moves.
It also checks monotonicity of the encoding on two small blocks
with independently chosen monotone functions of the data bits.
For Section~\ref{sec:cost} a separate two-block check compares
support by fixed-tag guesses with direct downset inclusion. It
intersects the downward closures of opposite signed words and
checks that no member supports a lower vertex. It also tests
strict inclusion between a base and a certificate projection.

The combined examples use named successors. They do not implement
the map from a machine description to the final automaton, the
quantification over all candidate recognizers, the constructions on
arbitrary structures in Theorem~\ref{thm:frames} and
Corollary~\ref{cor:positiveframes}, or the full arbitrary-gap
construction. No finite experiment establishes strictness or
undecidability.

\section*{Formalization}

The Lean~4 development proves the Main Theorem, the seventeen numbered
lemmas, propositions, theorems and corollaries from
Lemma~\ref{lem:strict} through Corollary~\ref{cor:costframes}, and
Facts~3.1, 4.2 and~5.2. The reductions act on codes for finite
transition tables and closed formulas. For the Main Theorem the
output describes a nondeterministic automaton on full infinite binary
trees over two letters. The upper bound uses enumeration and decidable
equivalence.

The proofs of Theorem~\ref{thm:cost} and Corollary~\ref{cor:costframes}
allow every pair of widths $3\le n<m$. The modal results cover the four
classes of Theorem~\ref{thm:frames}, including structures with dead ends.
The separate observation in Section~3 about two priorities takes a
decision procedure for nondeterministic \Buchi{} feasibility as a
hypothesis. None of the results listed above uses this hypothesis
or the decision procedure cited there from~\cite{PW}.

\section*{Author contributions and AI disclosure}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}